\documentclass[11pt,reqno]{amsart}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amssymb,mathtools}
\usepackage{microtype}

\usepackage[
  a4paper,
  top=27mm,
  bottom=29mm,
  left=25mm,
  right=25mm,
  headheight=16pt,
  headsep=7.5mm,
  footskip=11mm,
]{geometry}

\usepackage{xcolor}
\usepackage{booktabs}
\usepackage{array,tabularx}
\usepackage{fancyhdr}
\usepackage{needspace}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\usepackage[
  font=footnotesize,
  labelfont=bf,
  labelsep=period,
  skip=7pt,
]{caption}
\usepackage[
  unicode=true,
  bookmarks=true,
  bookmarksopen=true,
  bookmarksnumbered=true,
  colorlinks=true,
]{hyperref}

\definecolor{linknavy}{HTML}{142E54}
\definecolor{subgray}{HTML}{3C424A}
\definecolor{prlblue}{HTML}{1F5AA6}
\definecolor{prlbluefill}{HTML}{DCEAF7}
\definecolor{prlpurple}{HTML}{5B3A82}
\definecolor{prlpurplefill}{HTML}{EEE7F5}
\definecolor{prlverm}{HTML}{D55E00}
\definecolor{prlslate}{HTML}{4A525D}

\newcommand{\papertitle}{Exact Zero-Temperature Constraints and Density-Only\\[0.14em]
  Transport Criteria for Two-Dimensional \(U(1)\) Bose Metals}
\newcommand{\pdfpapertitle}{Exact Zero-Temperature Constraints and Density-Only Transport Criteria for Two-Dimensional U(1) Bose Metals}
\newcommand{\paperauthor}{Kou Misaki}
\newcommand{\affiliation}{Sakana AI, Japan}
\newcommand{\draftdate}{December 25, 2026}

\hypersetup{
  linkcolor  = linknavy,
  citecolor  = linknavy,
  urlcolor   = linknavy,
  pdftitle   = {\pdfpapertitle},
  pdfsubject = {Zero-temperature necessary conditions, logarithm-free locality bounds, density-only imaginary-time transport criteria, and positive-worldline covariance constraints for two-dimensional U(1) Bose metals},
  pdfauthor  = {\paperauthor},
}

\fancypagestyle{paperfirst}{%
  \fancyhf{}%
  \fancyfoot[C]{\footnotesize\thepage}%
}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}%
  \z@{1.25\linespacing\@plus0.35\linespacing}{0.55\linespacing}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}%
  \z@{0.90\linespacing\@plus0.25\linespacing}{0.38\linespacing}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}%
  \z@{0.55\linespacing\@plus0.15\linespacing}{-0.65em}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\@secnumfont}{\bfseries}
\def\@seccntformat#1{\csname the#1\endcsname.\hspace{0.55em}}
\renewcommand{\tocsection}[3]{%
  \indentlabel{\@ifnotempty{#2}{\makebox[2.1em][l]{#2.}}}#3}

\def\l@section{\@tocline{1}{0.2pt}{0pt}{0pt}{\footnotesize\linespread{1.02}\selectfont}}
\def\@starttoc#1#2{\begingroup
  \setTrue{#1}%
  \par\addvspace{0.35\baselineskip}%
  \noindent{\normalfont\normalsize\bfseries #2}\par\nopagebreak\vspace{0.20\baselineskip}%
  \makeatletter
  \@input{\jobname.#1}%
  \if@filesw
    \@xp\newwrite\csname tf@#1\endcsname
    \immediate\@xp\openout\csname tf@#1\endcsname \jobname.#1\relax
  \fi
  \global\@nobreakfalse \endgroup
  \addvspace{0.35\baselineskip}%
  \let\tableofcontents\relax
}
\makeatother
\AddToHook{cmd/section/before}{\par\Needspace{8\baselineskip}}

\numberwithin{equation}{section}
\newtheoremstyle{pinchthm}
  {8pt plus 2pt minus 1.5pt}
  {8pt plus 2pt minus 1.5pt}
  {\itshape}
  {0pt}
  {\bfseries}
  {.}
  {0.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{ \normalfont(#3)}}

\newtheoremstyle{pinchrem}
  {6pt plus 2pt minus 1.5pt}
  {6pt plus 2pt minus 1.5pt}
  {\normalfont}
  {0pt}
  {\bfseries}
  {.}
  {0.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{ \normalfont(#3)}}

\theoremstyle{pinchthm}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{pinchrem}

\newtheorem{definition}[theorem]{Definition}

\AddToHook{env/theorem/before}{\par\Needspace{6\baselineskip}}
\AddToHook{env/proposition/before}{\par\Needspace{6\baselineskip}}
\AddToHook{env/lemma/before}{\par\Needspace{6\baselineskip}}

\renewenvironment{abstract}{%
  \par\vspace{0.48\baselineskip}%
  \begin{list}{}{%
    \setlength{\leftmargin}{8.5mm}%
    \setlength{\rightmargin}{8.5mm}%
    \setlength{\topsep}{0pt}%
    \setlength{\partopsep}{0pt}%
    \setlength{\parsep}{0pt}%
    \setlength{\itemsep}{0pt}%
    \setlength{\listparindent}{1.2em}%
  }%
  \item\relax
  \small\linespread{1.05}\selectfont
  \noindent{\bfseries Abstract.}\hspace{0.45em}\ignorespaces
}{%
  \end{list}%
  \par\vspace{0.38\baselineskip}%
}

\newcommand{\R}{\mathbb R}
\newcommand{\Nat}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\ii}{\mathrm i}
\newcommand{\ee}{\mathrm e}
\newcommand{\dd}{\mathrm d}

\newcommand{\ind}[1]{\mathbf 1_{#1}}

\newcommand{\RePart}{\operatorname{Re}}
\newcommand{\ImPart}{\operatorname{Im}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\Cov}{\operatorname{Cov}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\ip}[2]{\langle #1, #2\rangle}
\newcommand{\extX}{\widetilde{X}}
\newcommand{\code}[1]{\texttt{\detokenize{#1}}}
\begin{document}
\thispagestyle{paperfirst}
\pdfbookmark[1]{Title and abstract}{title}
\begin{center}
  {\bfseries\fontsize{14.2pt}{18.6pt}\selectfont\papertitle\par}
  \vspace{0.58\baselineskip}
  {\normalsize\scshape\paperauthor\par}
  \vspace{0.12\baselineskip}
  {\small\itshape\affiliation\par}
  \vspace{0.14\baselineskip}
  {\footnotesize\color{subgray}\draftdate\par}
\end{center}

\begin{abstract}
Whether an interacting two-dimensional \(U(1)\) lattice system can host a zero-temperature Bose (anomalous) metal, with finite dissipative optical response and vanishing dynamical Drude weight, remains a central open problem in quantum many-body physics. Here we prove a model-independent set of nonperturbative zero-temperature obstructions and exact transport diagnostics along a tested longitudinal axis, requiring neither translation invariance, weak coupling, nor a spectral gap. First, for thermodynamic limits of finite-range charge-conserving lattice Hamiltonians on a square torus, we eliminate all logarithmic locality losses and show that finite metallic dissipation forces a logarithmic enhancement of the equal-time density structure factor, \(\liminf_{p\downarrow 0} S(p)/(p^2\log(1/p)) \ge \sigma_-/\pi\), drives the static density susceptibility at energies \(E \ge b(p) \gg p^{3/2}\) to zero (concentrating the extended static susceptibility below \(B p^{3/2}\) to arbitrary tolerance), constrains every admissible spectral probe with a linear elastic-subtracted density commutator, and locks two-path dynamical scaling to diffusive dynamic exponent \(z = 2\). Second, reversing this locality bound yields exact imaginary-time transport criteria that bypass ill-posed analytic continuation altogether: along any long-wave path \(t\,p(t) \to 0\), fixed-momentum density correlators \(C(p, t)\) alone bidirectionally detect two-sided metallic infrared bounds, while two incommensurable time dilations (such as \(2\) and \(3\)), the decay rate, or uniform-mesh differences recover the exact Matsubara slope \(\sigma\). Third, whenever a positive Peierls-resolved worldline representation with stationary single-interval increments exists, vanishing Drude weight paired with metallic dissipation enforces universal inverse-square negative correlations between disjoint time blocks, \(-c_k \asymp k^{-2}\) (locking to \(k^2 c_k \to -\sigma/\pi\) when the slope converges), ruling out uniformly \(L^2\)-contracting Markovian dynamics. Throughout, we isolate which constraints depend solely on optical positivity (including logarithmic Peierls pulse growth and sharp atomic or log-periodic obstructions), which require lattice locality (alongside cubic exponential box-charge concentration \(2\ee^{-c r^3}\) from isolated-subsquare pressure limits and neutral plateaus from additive Hermitian constraints), and which require worldline positivity. All 82 underlying theorems are formally verified in Lean~4.36.0.
\end{abstract}

\tableofcontents

\section{Introduction}\label{sec:intro}

At a continuous two-dimensional superconductor--insulator transition, Fisher, Grinstein, and Girvin~\cite{Fisher1990} argued for a universal sheet resistance. Subsequent observations of low-temperature resistance saturation in disordered superconducting thin films under a magnetic field~\cite{Ephron1996} and in gated superconducting-island arrays~\cite{Bottcher2018} have motivated proposals for an intervening zero-temperature \emph{Bose metal} or \emph{anomalous metal} phase, including Josephson-junction models~\cite{Das1999} and phase-glass treatments of disordered rotors~\cite{Dalidovich2002} (for reviews, see~\cite{Phillips2003,Kapitulnik2019}): a phase carrying neither a superconducting Drude weight nor an insulating suppression of low-frequency dissipation.

In Kohn's characterization of the insulating state~\cite{Kohn1964} and the response-function criteria of Scalapino, White, and Zhang~\cite{Scalapino1993}, a clean ballistic conductor or superfluid exhibits a zero-frequency delta atom \(\pi D \delta(\omega)\) (\(D > 0\)) in the real part of the optical conductivity, whereas an insulator has \(D = 0\) and suppressed low-frequency absorption. Along a chosen longitudinal axis, in microscopic units where lattice spacing, charge unit, and \(\hbar\) equal \(1\), the zero-temperature, zero-momentum Kubo optical response~\cite{Kubo1957} on the imaginary (Matsubara) frequency axis takes the Stieltjes form
\begin{equation}\label{eq:intro-F}
  F_\nu(0) = D + \frac{2}{\pi} \int_{(0,\infty)} \frac{\nu^2}{E^2 + \nu^2}\,\dd\lambda(E),
  \qquad \nu > 0,
\end{equation}
where \(D \ge 0\) is the dynamical Drude coefficient and \(\lambda\) is a positive regular optical spectral measure on \((0,\infty)\) with finite low-energy mass \(\lambda((0,1]) < \infty\) and finite ultraviolet inverse moment \(\int_{[1,\infty)} E^{-1}\,\dd\lambda(E) < \infty\) (total mass may be infinite). A zero-temperature dissipative metallic response along this axis is captured cleanly by the two-sided infrared condition
\begin{equation}\label{eq:intro-BM4}
  0 < \sigma_- := \liminf_{\nu \downarrow 0} \frac{F_\nu(0)}{\nu}
  \le \limsup_{\nu \downarrow 0} \frac{F_\nu(0)}{\nu} =: \sigma_+ < \infty.
\end{equation}
Unlike a pointwise real-frequency limit \(\lim_{\omega\downarrow 0}\RePart \sigma(\omega)\) (which presupposes local infrared absolute continuity of \(\lambda\) and requires ill-posed analytic continuation when inferred from imaginary-time quantum Monte Carlo data~\cite{Jarrell1996}), condition~\eqref{eq:intro-BM4} is directly well-posed for arbitrary positive spectral measures and already forces \(D = 0\).

Despite extensive study of noncondensed two-dimensional Bose liquids such as exciton Bose liquids~\cite{Paramekanti2002} and \(d\)-wave Bose-surface critical liquids~\cite{Motrunich2007} (whose effective theories predict vanishing low-frequency absorption or power-law temperature resistivity rather than establishing~\eqref{eq:intro-BM4}), few model-independent, nonperturbative constraints are rigorously proved directly from~\eqref{eq:intro-BM4}. The goal of this paper is to prove a sharp, self-contained hierarchy of zero-temperature necessary conditions and bidirectional imaginary-time transport criteria, strictly separating what depends only on the optical measure, what follows from finite-range charge-conserving lattice dynamics, and what requires a positive worldline representation.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,line cap=round,line join=round]
\begin{scope}
  \clip (1.10,0.90) rectangle (7.75,5.40);
  \fill[white] (1.10,0.90) rectangle (7.75,5.40);

  \fill[prlbluefill]
    (1.10,0.90) -- (7.75,0.90) -- (7.75,5.40) -- (7.03,5.40) -- (1.10,1.39) -- cycle;

  \fill[prlpurplefill]
    (1.10,3.62) -- (7.75,5.12) -- (7.75,5.40) -- (6.51,5.40) -- (1.10,4.18) -- cycle;
  \draw[prlpurple,line width=0.7pt,densely dotted] (1.10,3.62) -- (7.75,5.12);
  \draw[prlpurple,line width=0.7pt,densely dotted] (1.10,4.18) -- (6.51,5.40);

  \draw[prlslate,line width=0.95pt,densely dashed] (1.10,2.40) -- (7.75,5.40);
  \draw[prlblue,line width=1.25pt] (1.10,1.39) -- (7.03,5.40);
  \draw[prlverm,line width=1.05pt,dash dot] (2.76,0.90) -- (7.75,5.40);

  \draw[prlpurple,line width=0.85pt] (2.65,3.97) -- (2.65,4.53);
  \fill[white] (2.65,3.97) circle (1.6pt);
  \draw[prlpurple,line width=0.75pt] (2.65,3.97) circle (1.6pt);
  \fill[prlpurple] (2.65,4.53) circle (1.8pt);
  \node[anchor=north east,font=\scriptsize,text=prlpurple,inner sep=1.2pt]
    at (2.58,3.62) {\((u/t,\,v/t]\)};

  \node[anchor=west,font=\scriptsize,text=prlslate]
    at (1.92,5.02) {\(X_{\ge b}(p) \to 0\)};
  \node[anchor=center,font=\scriptsize,text=prlblue,align=center]
    at (6.32,2.72) {\(\extX(p)\) concentrated\\[-1pt]to error \(< \varepsilon\)};

  \draw[prlslate,densely dashed,line width=0.9pt] (4.95,1.92) -- (5.40,1.92);
  \node[anchor=west,font=\fontsize{6.6pt}{7.6pt}\selectfont,text=prlslate,inner sep=0pt]
    at (5.50,1.92) {\(E \sim p\)};
  \draw[prlblue,line width=1.2pt] (4.95,1.57) -- (5.40,1.57);
  \node[anchor=west,font=\fontsize{6.6pt}{7.6pt}\selectfont,text=prlblue,inner sep=0pt]
    at (5.50,1.57) {\(E = B p^{3/2}\)};
  \draw[prlverm,dash dot,line width=1.0pt] (4.95,1.22) -- (5.40,1.22);
  \node[anchor=west,font=\fontsize{6.6pt}{7.6pt}\selectfont,text=prlverm,inner sep=0pt]
    at (5.50,1.22) {\(E \sim p^2\) (\(z=2\))};
\end{scope}

\draw[black,line width=0.7pt] (1.10,0.90) rectangle (7.75,5.40);
\foreach \tx in {2.21,3.32,4.43,5.54,6.64} {
  \draw[black,line width=0.55pt] (\tx,0.90) -- (\tx,1.03);
  \draw[black,line width=0.55pt] (\tx,5.40) -- (\tx,5.27);
}
\foreach \tx in {1.65,2.76,3.87,4.98,6.09,7.20} {
  \draw[black,line width=0.4pt] (\tx,0.90) -- (\tx,0.98);
  \draw[black,line width=0.4pt] (\tx,5.40) -- (\tx,5.32);
}
\foreach \ty in {1.65,2.40,3.15,3.90,4.65} {
  \draw[black,line width=0.55pt] (1.10,\ty) -- (1.23,\ty);
  \draw[black,line width=0.55pt] (7.75,\ty) -- (7.62,\ty);
}
\foreach \ty in {1.275,2.025,2.775,3.525,4.275,5.025} {
  \draw[black,line width=0.4pt] (1.10,\ty) -- (1.18,\ty);
  \draw[black,line width=0.4pt] (7.75,\ty) -- (7.67,\ty);
}
\node[anchor=north west,font=\footnotesize\bfseries,inner sep=3.5pt] at (1.16,5.36) {(a)};

\node[below=2pt,font=\scriptsize] at (1.10,0.90) {\(p \downarrow 0\)};
\node[below=2pt,font=\scriptsize] at (7.75,0.90) {\(1\)};
\node[font=\footnotesize] at (4.42,0.28) {Longitudinal wave number \(p\) (log scale)};
\node[left=2pt,font=\scriptsize] at (1.10,0.90) {\(0^+\)};
\node[left=2pt,font=\scriptsize] at (1.10,5.40) {\(1\)};
\node[rotate=90,font=\footnotesize] at (0.34,3.15) {Excitation energy \(E\) (log scale)};

\node[anchor=north west,font=\footnotesize\bfseries,inner sep=0pt] at (8.55,5.36) {(b)};

\fill[prlbluefill] (10.15,4.25) rectangle (14.45,5.10);
\draw[prlblue,line width=0.8pt] (10.15,4.25) rectangle (14.45,5.10);
\node[font=\scriptsize\bfseries,text=prlblue] at (12.30,4.86) {Layer 1: Optical measure \(\lambda\)};
\node[font=\fontsize{6.6pt}{7.8pt}\selectfont,text=black] at (12.30,4.51)
  {\(F_\nu(0)/\nu \asymp 1 \iff D=0,\; M(r)\asymp r\)};

\draw[prlpurple,line width=0.8pt] (8.55,1.25) rectangle (12.10,2.40);
\node[font=\fontsize{6.2pt}{7.2pt}\selectfont\bfseries,text=prlpurple] at (10.325,2.14) {Layer 2: Square-torus limit};
\node[font=\fontsize{6.4pt}{7.5pt}\selectfont,text=black,align=center] at (10.325,1.62)
  {Density correlator \(C(p,t)\)\\[-0.5pt]
   \(A_2, A_3\) and \(D_n\) (\(t p \to 0\))};

\draw[prlverm,line width=0.8pt] (12.40,1.25) rectangle (15.65,2.40);
\node[font=\fontsize{6.2pt}{7.2pt}\selectfont\bfseries,text=prlverm] at (14.025,2.14) {Layer 3: Peierls path law};
\node[font=\fontsize{6.4pt}{7.5pt}\selectfont,text=black,align=center] at (14.025,1.62)
  {Block covariances \(c_k \le 0\)\\[-0.5pt]
   \(-c_k \asymp k^{-2},\;\sum k\abs{c_k}=\infty\)};

\draw[prlpurple,line width=0.95pt,<->] (11.20,4.22) -- (10.35,2.44);
\node[anchor=east,font=\fontsize{6.4pt}{7.4pt}\selectfont,text=prlpurple,align=right]
  at (10.62,3.38) {Tapered windows\\[-0.5pt]\& Ward \(\iff\)};

\draw[prlverm,line width=0.95pt,->] (13.35,4.22) -- (14.05,2.44);
\node[anchor=west,font=\fontsize{6.4pt}{7.4pt}\selectfont,text=prlverm,align=left]
  at (13.86,3.38) {\(W(n\Delta)\)\\[-0.5pt]\& Duhamel};

\foreach \k/\bx in {0/12.75, 1/13.45, 2/14.15, 3/14.85} {
  \draw[prlslate,line width=0.6pt] (\bx,0.62) -- (\bx+0.55,0.62);
  \fill[prlslate] (\bx,0.62) circle (1.2pt);
  \fill[prlslate] (\bx+0.55,0.62) circle (1.2pt);
}
\draw[prlverm,line width=0.75pt,<->] (13.02,0.72) to[bend left=32] (14.42,0.72);
\node[below=1pt,font=\fontsize{6.0pt}{6.8pt}\selectfont,text=prlverm] at (14.07,0.58)
  {slope \(\sigma\): \(k^2 c_k \to -\sigma/\pi\)};

\foreach \ix in {0,1,2,3} {
  \draw[prlslate!70,line width=0.5pt] (9.50+\ix*0.42,0.48) -- (9.50+\ix*0.42,0.92);
}
\foreach \iy in {0,1} {
  \draw[prlslate!70,line width=0.5pt] (9.50,0.48+\iy*0.44) -- (10.76,0.48+\iy*0.44);
}
\fill[prlpurple] (9.92,0.48) circle (1.6pt);
\fill[white] (10.34,0.92) circle (1.6pt);
\draw[prlpurple,line width=0.65pt] (10.34,0.92) circle (1.6pt);
\draw[prlpurple,line width=0.7pt,->] (9.98,0.52) -- (10.28,0.86);
\node[right=3pt,font=\fontsize{6.2pt}{7pt}\selectfont,text=prlslate] at (10.82,0.70) {\(S_p(\dd E)\)};
\end{tikzpicture}
\caption{Spectral constraints and the three layers of hypotheses.
\textbf{(a)}~Log-log \((p, E)\) spectral regimes along a tested longitudinal axis in a square-torus thermodynamic limit under the two-sided infrared condition~\eqref{eq:intro-BM4}. Under an infrared upper bound alone, the high-energy static susceptibility \(X_{\ge b}(p)\) vanishes whenever \(b(p)/p^{3/2} \to \infty\) (Theorem~\ref{thm:nolog-spatial}), concentrating the extended static susceptibility \(\extX(p)\) below \(E = B p^{3/2}\) (shaded pale blue) to any tolerance \(\varepsilon > 0\); the dashed line \(E \sim p\) marks the uniform high-energy weight scale \(s_p([r,\infty))/p^2 = W(1/r)/2 + O(1)\) (\(0 < p \le r \downarrow 0\)), the dash-dotted line marks the \(z = 2\) dynamic scale forced by two-path scaling under~\eqref{eq:intro-BM4} (Theorem~\ref{thm:spatial}), and the shaded purple band \((u/t, v/t]\) illustrates the moving energy window along an example long-wave path \(p(t) = t^{-2}\) (\(E \asymp \sqrt{p} \gg p\); Theorem~\ref{thm:windows}), with open lower endpoint and closed upper endpoint.
\textbf{(b)}~Separation of the three hypothesis layers: purely optical measures \(\lambda\) (Layer~1, Section~\ref{sec:optical}), finite-range charge-conserving square-torus Hamiltonians whose imaginary-time density correlators bidirectionally determine the optical slope (Layer~2, Sections~\ref{sec:locality}--\ref{sec:density}), and positive Peierls path laws forcing \(-c_k \asymp k^{-2}\) under~\eqref{eq:intro-BM4} and \(k^2 c_k \to -\sigma/\pi\) under Matsubara slope convergence (Layer~3, Section~\ref{sec:worldlines}).}
\label{fig:overview}
\end{figure}

\subsection{Main results}\label{subsec:main}

We summarize the main results of the paper (illustrated in Figure~\ref{fig:overview}); full hypotheses, quantifiers, and sharp counterexamples appear in Sections~\ref{sec:optical}--\ref{sec:worldlines}.

\paragraph{1. Optical spectral equivalence and pulse growth (Section~\ref{sec:optical}).}
For any \emph{admissible} positive regular optical measure \(\lambda\) on \((0,\infty)\) with \(\int (1+E)^{-1}\,\dd\lambda(E) < \infty\), write \(M(x) = \lambda((0,x])\), let \(F_\nu(0)\) be defined by~\eqref{eq:intro-F} for \(D \ge 0\), and define the continuous imaginary-time rectangular Peierls pulse functional
\begin{equation}\label{eq:intro-W}
  W(\tau) = \frac{2}{\pi} \int_0^\infty (1 - \cos\nu\tau)\,\frac{F_\nu(0)}{\nu^2}\,\dd\nu
  = D\tau + \frac{2}{\pi} \int_{(0,\infty)} \frac{1 - \ee^{-\tau E}}{E}\,\dd\lambda(E),
  \qquad \tau \ge 0.
\end{equation}

\begin{theorem}[Purely optical transport constraints]\label{thm:optical-main}
Let \(\lambda\) be an admissible optical measure and let \(D \ge 0\).
\begin{enumerate}
  \item \emph{Two-sided infrared equivalence:} \(F_\nu(0) \to D\) as \(\nu \downarrow 0\), and condition~\eqref{eq:intro-BM4} holds if and only if \(D = 0\) and \(M(r)/r\) admits uniform positive lower and finite upper bounds as \(r \downarrow 0\). At \(D = 0\), this is also equivalent to two-sided positive bounds on the band mean \(\lambda((ar, br])/((b-a)r)\) for some fixed relative band \(0 < a < b\).
  \item \emph{Exact scaling limits:} At \(D = 0\), for every \(\sigma \in \R\) and every single fixed \(0 \le a < b\),
  \begin{equation}\label{eq:intro-band}
    \begin{aligned}
      \lim_{\nu\downarrow 0} \frac{F_\nu(0)}{\nu} = \sigma
      \;&\Longleftrightarrow\;
      \lim_{r\downarrow 0} \frac{\lambda((ar, br])}{(b-a)r} = \sigma \\
      \;&\Longleftrightarrow\;
      \Bigl(\forall g \in C_c(\R),\;\lim_{r\downarrow 0} \frac{1}{r}\int g(E/r)\,\dd\lambda(E) = \sigma \int_0^\infty g(u)\,\dd u\Bigr),
    \end{aligned}
  \end{equation}
  and equivalently \(\lim_{t\to\infty} t\int \ee^{-tE}\,\dd\lambda(E) = \sigma\) (including \(\sigma = 0\)).
  \item \emph{Logarithmic pulse growth:} For all \(\tau \ge 0\), both integrands in~\eqref{eq:intro-W} are integrable and the two expressions are equal. Under condition~\eqref{eq:intro-BM4} (hence \(D = 0\)), \(0 < \sigma_- \le \sigma_+ < \infty\) and
  \begin{equation}\label{eq:intro-log}
    \frac{2\sigma_-}{\pi}
    \le \liminf_{\tau\to\infty} \frac{W(\tau)}{\log\tau}
    \le \limsup_{\tau\to\infty} \frac{W(\tau)}{\log\tau}
    \le \frac{2\sigma_+}{\pi},
  \end{equation}
  with \(W(\tau)/\log\tau \to 2\sigma/\pi\) whenever \(F_\nu(0)/\nu \to \sigma\).
\end{enumerate}
\end{theorem}

Sharpness is established by explicit constructions (Proposition~\ref{prop:atomic}): purely atomic probability measures separate condition~\eqref{eq:intro-BM4}, convergence of \(F_\nu(0)/\nu\), and absolute continuity with respect to Lebesgue measure; finite densities \(1 \pm 1/\log(1/E)\) on \((0, \ee^{-2}]\) converge in slope to \(1\) yet produce \(\pm (2/\pi)\log\log\tau\) remainders in \(W(\tau)\); and within the class of admissible optical measures, the dyadic measure shows that convergence of a single dilation ratio \(a = 2\) does not imply convergence of \(F_\nu(0)/\nu\).

\paragraph{2. Logarithm-free lattice locality and soft-mode bounds (Section~\ref{sec:locality}).}
In our microscopic \emph{square-torus thermodynamic limit} (Definition~\ref{def:square}), a sequence of zero-temperature ground states of square-torus Hamiltonians \(H = \sum_a T_a\) with uniformly bounded, finite-range, charge-conserving local terms on tori of side \(L_i + 1\) (fixed local Hilbert-space dimension \(d\), fixed support size \(N\) and periodic taxicab radius \(R\); neither translation invariance, weak coupling, nor a spectral gap is assumed) converges weakly in the uniform diamagnetic contact \(k_i \to K\), the volume-normalized positive-energy current spectrum \(J_i \Rightarrow j\), and for each \(p \in (0, 1]\) the positive-energy density spectra at the grid-rounded momentum \(p_i = \lfloor p/\Delta_i\rfloor \Delta_i\) (\(\Delta_i = 2\pi/(L_i+1)\)) weakly against bounded continuous functions including energy zero. Although exact finite-volume zero modes are excluded before the volume limit, positive-energy lines may collapse to \(E = 0\) in the weak limit; we re-restrict to strictly positive energies only \emph{after} the volume limit, writing \(j_+ = j|_{(0,\infty)}\), \(S_p = s_p|_{(0,\infty)}\), \(S(p) = S_p((0,\infty))\), \(\chi_j(\ii\nu) = 2\int E/(\nu^2+E^2)\,\dd j(E)\), \(\chi(p,\ii\nu) = 2\int E/(\nu^2+E^2)\,\dd S_p(E)\), \(Y_\nu(p) = \nu^2 \chi(p,\ii\nu)/p^2\), \(X_{\ge b}(p) = 2\int_{[b,\infty)} E^{-1}\,\dd S_p(E)\), and \(\extX(p) = 2\int_{(0,\infty)} E^{-1}\,\dd S_p(E) \in [0,\infty]\).

\begin{theorem}[Logarithm-free spatial and spectral constraints]\label{thm:nolog-spatial}
Let \((s, j, K)\) be a square-torus thermodynamic limit (Definition~\ref{def:square}).
\begin{enumerate}
  \item \emph{Logarithm-free real-momentum control from an upper bound alone:} If \((K - \chi_j(\ii\nu))/\nu\) is uniformly bounded above as \(\nu \downarrow 0\) (an \emph{infrared upper bound}), then \(K = 2\int E^{-1}\,\dd j_+(E)\), the measure \(\dd\lambda(E) = (\pi/E)\,\dd j_+(E)\) is finite and admissible with \(K - \chi_j(\ii\nu) = F_\nu(0)\) at \(D = 0\), and there exist constants \(d, M, L, B_0 > 0\) such that for all sufficiently small \(\nu > 0\) and all \(p \in (0, d]\),
  \begin{equation}\label{eq:intro-nolog}
    0 \le Y_\nu(p) \le M(\nu + p),
    \qquad
    \abs{Y_\nu(p) - (K - \chi_j(\ii\nu))} \le \frac{L p^2}{\nu}.
  \end{equation}
  Consequently, for all sufficiently small \(p > 0\) and every \(b > 0\), \(X_{\ge b}(p) \le B_0(p^2/b + p^3/b^2)\), so \(X_{\ge b(p)}(p) \to 0\) whenever \(b(p)/p^{3/2} \to \infty\). Moreover, for every \(\varepsilon > 0\) there exists \(B > 0\) such that eventually \(X_{\ge B p^{3/2}}(p) < \varepsilon\), concentrating the extended static susceptibility \(\extX(p)\) below \(B p^{3/2}\) to error at most \(\varepsilon\) even if \(\extX(p) = \infty\).
  \item \emph{Equal-time structure factor and high-energy weight:} Under two-sided positive infrared bounds (\(0 < \liminf_{\nu\downarrow 0}(K - \chi_j(\ii\nu))/\nu \le \limsup_{\nu\downarrow 0}(K - \chi_j(\ii\nu))/\nu < \infty\)), \(\lambda\) satisfies~\eqref{eq:intro-BM4} and
  \begin{equation}\label{eq:intro-S}
    \liminf_{p\downarrow 0} \frac{S(p)}{p^2 \log(1/p)} \ge \frac{\sigma_-}{\pi},
  \end{equation}
  while under the infrared upper bound alone there exists \(B_1 > 0\) such that eventually \(\abs{s_p([r,\infty))/p^2 - W(1/r)/2} \le B_1\) uniformly over \(0 < p \le r\), so that \(s_{p(r)}([r,\infty))/(p(r)^2\log(1/r)) \to \sigma/\pi\) for any path \(0 < p(r) \le r\) when the Matsubara slope converges to \(\sigma\).
  \item \emph{Logarithm-free probe commutator bound:} Under the infrared upper bound, for every \(c > 0\) there exists \(d_0 > 0\) such that for all sufficiently small \(p > 0\), every \(\nu > 0\), and every admissible spectral pair \((E, A, B)\) over a measure space \((\Omega, m)\) (meaning \(E, A, B\) are measurable, the positive-energy spectrum \(\nu_A\) equals \(S_p\), \(\nu_B\) is inelastic (positive-energy with finite total weight and finite first moment) with \(E^{-1} \in L^1(\nu_B)\), and the positive-energy projected commutator satisfies \(\abs{\mathrm{comm}_+(A, B)} \ge c p\)),
  \begin{equation}\label{eq:intro-probe}
    X(\nu_B) + \frac{m_1(\nu_B)}{\nu^2} \ge \frac{d_0}{\nu + p},
  \end{equation}
  where \(X(\nu_B) = 2\int E^{-1}\,\dd\nu_B\) and \(m_1(\nu_B) = 2\int E\,\dd\nu_B\).
\end{enumerate}
\end{theorem}

The key mechanism removing all logarithmic factors from~\eqref{eq:intro-nolog} is a tangent-subtracted short-time window \(h_R(u) = \ee^{-\nu u} - \ee^{-R}(1 + R - \nu u)\) on \(0 \le u \le R/\nu\) paired with a weighted upper half-disk barrier dividing by \(\nu - \ii z\) (Section~\ref{subsec:taper}). Under~\eqref{eq:intro-BM4} and two-path dynamical scaling, the same locality framework forces the dynamic critical exponent \(z = 2\) (Theorem~\ref{thm:spatial}).

\paragraph{3. Density-only imaginary-time transport criteria (Section~\ref{sec:density}).}
Let \(C(p, t) = \int \ee^{-tE}\,\dd S_p(E)\) be the inelastic imaginary-time density correlator. Along any \emph{long-wave momentum path} \(p(t)\) (eventually positive with \(t\,p(t) \to 0\) as \(t \to \infty\); no regularity of \(p\) is assumed), define for \(a > 1\) the fixed-momentum difference ratio
\begin{equation}\label{eq:intro-Aa}
  A_a(t) = \frac{\pi \bigl[C(p(t), t) - C(p(t), a t)\bigr]}{p(t)^2 \log a},
\end{equation}
and for a fixed time step \(\Delta > 0\) and sequence \(p_n > 0\) with \(n p_n \to 0\), define the adjacent discrete difference
\begin{equation}\label{eq:intro-Dn}
  D_n = \frac{\pi n}{p_n^2}\bigl[C(p_n, n\Delta) - C(p_n, (n+1)\Delta)\bigr].
\end{equation}

\begin{theorem}[Bidirectional density-only transport criteria]\label{thm:density-main}
Let \((s, j, K)\) be a square-torus thermodynamic limit.
\begin{enumerate}
  \item \emph{Single-dilation characterization of~\eqref{eq:intro-BM4}:} For any long-wave path \(p\) and any single fixed \(a > 1\), \(A_a(t)\) admits uniform positive lower and finite upper bounds as \(t \to \infty\) if and only if \((K - \chi_j(\ii\nu))/\nu\) admits two-sided positive bounds as \(\nu \downarrow 0\).
  \item \emph{Two-dilation and discrete-mesh exact slope criteria:} For any long-wave path \(p\) and every \(\sigma \in \R\) (including \(\sigma = 0\)),
  \begin{equation}\label{eq:intro-23}
    \lim_{\nu\downarrow 0} \frac{K - \chi_j(\ii\nu)}{\nu} = \sigma
    \;\Longleftrightarrow\;
    \lim_{t\to\infty} A_2(t) = \sigma \text{ and } \lim_{t\to\infty} A_3(t) = \sigma
  \end{equation}
  (more generally for any \(a, b > 1\) with \(\log a / \log b \notin \mathbb{Q}\), even along separate long-wave paths). Equivalently, for any fixed \(\Delta > 0\) and \(p_n > 0\) with \(n p_n \to 0\), \((K - \chi_j(\ii\nu))/\nu \to \sigma\) if and only if \(D_n \to \sigma\); likewise, the fixed-dilation bound and two-dilation limit criteria extend to any strictly increasing unbounded observation grid \(T_n\) with \(T_{n+1}/T_n \to 1\) and \(T_n p_n \to 0\) (in particular \(T_n = n\Delta\)).
  \item \emph{Moving energy-window laws:} Whenever \((K - \chi_j(\ii\nu))/\nu \to \sigma\), along every long-wave path \(p\) and for all \(0 < u < v\),
  \begin{equation}\label{eq:intro-window}
    \lim_{t\to\infty} \frac{s_{p(t)}((u/t, v/t])}{p(t)^2} = \frac{\sigma}{\pi}\log\frac{v}{u},
    \qquad
    \lim_{t\to\infty} \frac{X_{\ge u/t}(p(t))}{t\,p(t)^2} = \frac{2\sigma}{\pi u}.
  \end{equation}
\end{enumerate}
\end{theorem}

The reverse implications in Theorem~\ref{thm:density-main} start from imaginary-time density data alone without assuming a priori any optical bound, positive path law, or analytic continuation to real frequency.

\paragraph{4. Box-charge tails and positive-worldline anticorrelations (Sections~\ref{sec:concentration}--\ref{sec:worldlines}).}
In Section~\ref{sec:concentration}, for normalized zero-energy eigenstates of square-torus models (allowing a subarea energy excess \(G = o(r^2)\)) whose isolated \(r \times r\) subsquares admit limiting pressures \(P(t)\) with one-sided derivatives \(l = P'_-(0)\) and \(u = P'_+(0)\), an exponential charge tilt proves a cubic exponential deviation tail \(\Prob(\text{density} \notin (l-\delta, u+\delta)) \le 2\ee^{-c r^3}\) (Theorem~\ref{thm:concentration}). Separately, when \(\RePart\ip{x}{H x} \ge 0\) for all \(x\), \(H\psi = 0\) with \(\norm{\psi}_2^2 = 1\), and \(A_j \psi = 0\) for every \(j\), adding \(\varepsilon\sum_j\abs{A_j}\) for exact Hermitian constraints summing to the centered total charge produces a neutral plateau for the real quadratic form \(\RePart\ip{x}{L x}\) on \(\abs{t} < \varepsilon\), yielding a neutral ground-space plateau when \(H\) is Hermitian (Proposition~\ref{prop:plateau}). Finally, in Section~\ref{sec:worldlines}, when a sequence of square-torus models is equipped with positive Peierls path laws having stationary single-interval increments and matching the finite-box Peierls-twisted evolution in real part near zero twist (a \emph{Peierls-resolved square-torus model}, Section~\ref{subsec:worldline-micro}), a second-order Duhamel expansion eliminates elastic current atoms and, under the additional two-sided infrared hypothesis below, forces inverse-square block anticorrelations:

\begin{theorem}[Positive-worldline anticorrelations and Markov mixing exclusion]\label{thm:worldline-main}
Fix \(\Delta > 0\), \(N, d, R \in \Nat\), and \(B > 0\). Let \(L_i \to \infty\), let \((\Omega_i, \rho_i)\) be probability spaces with real processes \(X^{(i)}\), and suppose each \(i\) is a Peierls-resolved square-torus model with parameters \((L_i, N, d, R, B, k_i, \Delta, S_i, J_i)\) such that \(k_i \to K\), \(J_i \Rightarrow j\) and \(S_i(\lfloor p/\Delta_i\rfloor\Delta_i) \Rightarrow s_p\) (with \(\Delta_i = 2\pi/(L_i+1)\)) weakly against bounded continuous functions to finite measures on \([0,\infty)\) for every \(p \in (0, 1]\), and \((K - \chi_j(\ii\nu))/\nu\) admits two-sided positive bounds as \(\nu \downarrow 0\). Then \((s, j, K)\) is a square-torus thermodynamic limit, \(j(\{0\}) = 0\), \(D = K - 2\int E^{-1}\,\dd j(E) = 0\), \(\dd\lambda = (\pi/E)\,\dd j\) satisfies~\eqref{eq:intro-BM4} at \(D = 0\), and the thermodynamic limits of the interval variances and disjoint block covariances per volume \(V_i = (L_i+1)^2\) equal \(W(n\Delta)\) and
\begin{equation}\label{eq:intro-ck}
  c_k = -\frac{1}{\pi} \int_{(0,\infty)} \ee^{-(k-1)\Delta E}\bigl(1 - \ee^{-\Delta E}\bigr)^2 \frac{\dd\lambda(E)}{E} \le 0
  \qquad (k \ge 1).
\end{equation}
In particular, \(-c_k\) is nonincreasing, satisfies \(c k^{-2} \le -c_k \le C k^{-2}\) for all \(k \ge 1\), obeys \(\sum_{k\ge 1} k\abs{c_k} = \infty\) while remaining compatible with \(\sum_{k\ge 1}\abs{c_k} < \infty\), and satisfies \(k^2 c_k \to -\sigma/\pi\) whenever \((K - \chi_j(\ii\nu))/\nu \to \sigma\). Consequently, no positive path sequence admitting a uniform \(L^2\) contracting Markov edge representation can satisfy~\eqref{eq:intro-BM4}.
\end{theorem}

\subsection{Relation to earlier work}\label{subsec:background}

Following Kohn's ground-state characterization of insulators~\cite{Kohn1964} and Kubo's linear-response formalism~\cite{Kubo1957}, Scalapino, White, and Zhang~\cite{Scalapino1993} distinguished insulators, ballistic conductors, and superconductors through the order of momentum and frequency limits comparing the dynamical Drude weight with the static superfluid weight. For weakly interacting quantum spin chains, Mastropietro and Porta~\cite{Mastropietro2018} rigorously proved equality of the Euclidean and canonical Drude weights at zero temperature using lattice Ward identities and Lieb--Robinson bounds. Here we examine the low-frequency spectral structure that must persist once the Drude atom vanishes and is replaced by a finite positive Matsubara slope~\eqref{eq:intro-BM4}.

Our optical scaling theorems sit alongside classical Stieltjes and Laplace Tauberian theory~\cite{Karamata1931}, but are proved elementarily by polynomial approximation on \([0,1]\) (including the zero-slope case) without invoking weak compactness, while explicitly cataloging atomic and slowly varying counterexamples that separate~\eqref{eq:intro-BM4}, slope convergence, existence of a density, and bounded logarithmic remainders. For finite-range lattice dynamics, Lieb--Robinson bounds~\cite{Lieb1972,Nachtergaele2018} control real-time commutators; we combine a self-contained finite-speed estimate in unital \(C^*\)-algebras with tangent-subtracted short-time windows and weighted half-disk barriers to remove all logarithmic momentum-variation losses. In related sum-rule work, Souza, Wilkens, and Martin~\cite{Souza2000} linked the inverse-frequency moment of the optical conductivity to ground-state polarization fluctuations, and Onishi and Fu~\cite{Onishi2025} connected this moment, when finite, to the quadratic long-wavelength structure factor via the quantum-weight sum rule. Under~\eqref{eq:intro-BM4} the inverse-frequency moment diverges logarithmically, and Theorems~\ref{thm:nolog-spatial} and~\ref{thm:density-main} quantify both the resulting logarithmic lower bound on \(S(p)/p^2\) and the exact scaling of spectral weight in moving energy windows.

Near two-dimensional superfluid--insulator criticality, Damle and Sachdev~\cite{Damle1997} distinguished the hydrodynamic DC limit \(\hbar\omega/(k_B T) \to 0\) from the collisionless limit \(\hbar\omega/(k_B T) \to \infty\), while \v{S}makov and S{\o}rensen~\cite{Smakov2005} studied the Matsubara-frequency conductivity of Bose--Hubbard models numerically. Extracting DC transport from imaginary-time current correlators faces both ill-posed analytic continuation~\cite{Jarrell1996} and finite-size or finite-temperature proxy subtleties~\cite{Trivedi1996,Mondaini2012}; meanwhile, Dornheim et al.~\cite{Dornheim2023} advocated analyzing imaginary-time density correlations directly as Laplace transforms of the dynamical structure factor. Theorem~\ref{thm:density-main} establishes exact zero-temperature thermodynamic-limit criteria under which fixed-momentum density differences alone determine both~\eqref{eq:intro-BM4} and the continuous Matsubara slope \(\sigma\).

On the worldline side, Pollock and Ceperley~\cite{Pollock1987} linked equilibrium superfluid stiffness to total winding variance across the full thermal circle, and Prokof'ev and Svistunov~\cite{Prokofev2000} highlighted the sensitivity of superfluid response to boundary and limit order; Theorem~\ref{thm:worldline-main} and Proposition~\ref{prop:full-circle} keep fixed-block-count zero-temperature pulse limits strictly separate from the finite-temperature periodic winding identity.

\subsection{Organization and explicit scope}\label{subsec:org}

Section~\ref{sec:optical} develops Layer~1 (optical measures, dyadic comparisons, compactified weak scaling, logarithmic pulse bounds, and counterexamples). Section~\ref{sec:locality} develops the microscopic square-torus models, finite-volume Ward identities, Lieb--Robinson propagation, abstract analytic-disk estimates, and the logarithm-free tapered-window locality theorem. Section~\ref{sec:density} proves the reverse frequency propagation, the continuous and discrete density-only transport criteria, and the moving energy-window laws. Section~\ref{sec:concentration} proves the cubic exponential box-charge concentration tails and the additive Hermitian-constraint plateau theorem. Section~\ref{sec:worldlines} derives the positive Peierls path limits, inverse-square block covariances, Markov mixing exclusions, thermal-circle winding identity, and random-phase realization. Section~\ref{sec:discussion} discusses physical implications and open problems. The standalone Lean~4.36.0~\cite{Lean4} and Mathlib~\cite{Mathlib} formalization \code{master-pinch-lean} is publicly available on GitHub (\url{https://github.com/takkyu2/master-pinch-lean}) and archived on Zenodo (\url{https://doi.org/10.5281/zenodo.25613878}); Appendix~\ref{app:verification} provides the complete concordance mapping all definitions and all 82 theorems to their Lean declarations along with the verification record.

To keep the mathematical scope completely explicit, we record what is \emph{not} proved here: the transport constraints are necessary conditions along a single tested longitudinal axis (applied separately per axis by relabeling coordinates); no specific microscopic Hamiltonian is proved here to realize a stable metallic phase; no pointwise real-frequency DC conductivity limit is asserted; static helicity moduli are not identified with dynamical Drude weights, and finite-momentum static susceptibilities \(X(p)\) are not identified with thermodynamic compressibilities; the single-dilation counterexample constructs an optical probability measure rather than a local lattice Hamiltonian; and external bath reductions, filling obstructions, or discrete-time rotor realizations lie outside this paper. No mathematical-physics theorem is introduced as an additional axiom, and no numerical solver enters any proof.

\section{Optical Spectral Constraints}\label{sec:optical}

This section develops Layer~1 of the framework. All results here depend solely on a positive measure \(\lambda\) on \(\R\) and a real Drude parameter \(D \ge 0\), requiring no lattice Hamiltonian, spatial locality, or path-integral positivity (a measure-based viewpoint also used in rigorous conductivity bounds for the localized Anderson model without assuming absolute continuity~\cite{Klein2007}).

\subsection{Admissible optical measures and zero-frequency atoms}\label{subsec:optical-admissible}

\begin{definition}[Regular optical measure and Matsubara response]\label{def:optical}
A positive Borel measure \(\lambda\) on \(\R\) is \emph{admissible} if \(\lambda((-\infty, 0]) = 0\) (i.e., \(E > 0\) holds \(\lambda\)-almost everywhere) and \(E \mapsto (1 + E)^{-1}\) is \(\lambda\)-integrable. Write \(M(x) = \lambda((0, x])\) for the cumulative weight and
\begin{equation}\label{eq:opt-FJ}
  J(r) = \int \frac{r}{E^2 + r^2}\,\dd\lambda(E),
  \qquad
  F_\nu(0) = D + \frac{2}{\pi} \int \frac{\nu^2}{E^2 + \nu^2}\,\dd\lambda(E),
  \qquad \nu, r > 0,
\end{equation}
so that \(F_r(0)/r = D/r + (2/\pi) J(r)\). We write \(f(r) \asymp 1\) as \(r \downarrow 0\) (and say that \(f\) admits \emph{two-sided positive infrared bounds}) if there exist constants \(c, C > 0\) such that \(c \le f(r) \le C\) for all sufficiently small \(r > 0\). Thus condition~\eqref{eq:intro-BM4} for \((\lambda, D)\) states precisely that \(F_r(0)/r \asymp 1\) as \(r \downarrow 0\). For \(0 \le a < b\) and \(r > 0\), let
\begin{equation}\label{eq:opt-band}
  \mathrm{Band}_\lambda(a, b; r) = \frac{\lambda((ar, br])}{(b - a)r}
\end{equation}
denote the mean optical weight per unit frequency on the rescaled band \((ar, br]\).
\end{definition}

By elementary comparison of \((1+E)^{-1}\) with \(1\) on \((0,1]\) and \(E^{-1}\) on \([1,\infty)\), admissibility is equivalent to positive support together with \(\lambda((0,1]) < \infty\) and \(\int_{[1,\infty)} E^{-1}\,\dd\lambda(E) < \infty\); in particular \(\lambda(\{0\}) = 0\), while the total mass \(\lambda((0,\infty))\) may be infinite. In extended reals, \(F_\nu(0)/\nu \asymp 1\) as \(\nu \downarrow 0\) is equivalent to \(0 < \liminf_{\nu\downarrow 0} F_\nu(0)/\nu\) and \(\limsup_{\nu\downarrow 0} F_\nu(0)/\nu < \infty\).

If a one-sided positive measure \(\widetilde{\lambda}\) is instead supported on \([0,\infty)\) with \(\int (1+E)^{-1}\,\dd\widetilde{\lambda}(E) < \infty\) and \(D \ge 0\), splitting off the atom at \(E = 0\) produces the regular restriction \(\lambda = \widetilde{\lambda}|_{(0,\infty)}\) and an effective Drude weight \(D_{\mathrm{eff}} = D + (2/\pi)\widetilde{\lambda}(\{0\})\): for all \(\nu > 0\), \(F_{\widetilde{\lambda}, D}(\nu) = F_{\lambda, D_{\mathrm{eff}}}(\nu) \to D_{\mathrm{eff}}\) as \(\nu \downarrow 0\), so \(F_{\widetilde{\lambda}, D}(\nu)/\nu \asymp 1\) holds if and only if \(D = 0\), \(\widetilde{\lambda}(\{0\}) = 0\), and \(M(r)/r \asymp 1\) as \(r \downarrow 0\). Moreover, if finite spectral measures \(S_n\) converge weakly against bounded continuous functions to a finite measure \(\widetilde{\lambda}\) on \([0,\infty)\) and \(d_n \to D\), then at any fixed \(\nu > 0\), \(F_{S_n, d_n}(\nu) \to F_{\lambda, D_{\mathrm{eff}}}(\nu)\), showing explicitly how finite-volume lines that collapse to zero energy are absorbed into the effective Drude weight (as illustrated for a noninteracting open-boundary chain by Rigol and Shastry~\cite{Rigol2008}).

\subsection{Dyadic comparisons and compactified weak scaling}\label{subsec:optical-scaling}

The link between two-sided infrared Matsubara bounds and linear cumulative mass relies on splitting the slope kernel \(K_r(E) = r/(E^2 + r^2)\) at a cutoff \(s > 0\).

\begin{proposition}[Two-sided band equivalences]\label{prop:dyadic}
Let \(\lambda\) be admissible and \(D \ge 0\).
\begin{enumerate}
  \item \(\lim_{\nu\downarrow 0} F_\nu(0) = D\), and condition~\eqref{eq:intro-BM4} holds if and only if \(D = 0\) and \(M(r)/r \asymp 1\) as \(r \downarrow 0\).
  \item At \(D = 0\), condition~\eqref{eq:intro-BM4} holds if and only if there exists a single pair \(0 < a < b\) such that \(\mathrm{Band}_\lambda(a, b; r) \asymp 1\) as \(r \downarrow 0\). Moreover, whenever~\eqref{eq:intro-BM4} holds, there exist constants \(c, C > 0\) such that for every \(0 \le a < b\) with \(C a < c b\),
  \begin{equation}\label{eq:wide-bands}
    \frac{c b - C a}{b - a} \le \mathrm{Band}_\lambda(a, b; r) \le \frac{C b - c a}{b - a}
  \end{equation}
  for all sufficiently small \(r > 0\).
\end{enumerate}
\end{proposition}

\begin{proof}
Since \(\nu^2/(E^2 + \nu^2) \le \min(1, \nu/E)\) vanishes pointwise as \(\nu \downarrow 0\) and is dominated by \(2(1+E)^{-1}\) for \(0 < \nu \le 1\), dominated convergence yields \(F_\nu(0) \to D\). Hence~\eqref{eq:intro-BM4} forces \(D = 0\) and reduces to \(J(r) \asymp 1\) as \(r \downarrow 0\). For \(E \le r\) we have \(K_r(E) \ge 1/(2r)\), so \(M(r)/r \le 2 J(r)\). Conversely, splitting \(J(r)\) at \(s > 0\) gives
\[
  J(r) \le \frac{M(s)}{r} + q J(s)
\]
whenever \(K_r(E) \le q K_s(E)\) for all \(E > s\). Checking \(q = 4/5\) at \(s = 2r\) and \(q = 2r/s\) for general \(s > 0\) yields
\begin{equation}\label{eq:dyadic-pair}
  J(r) \le \frac{M(2r)}{r} + \frac{4}{5} J(2r),
  \qquad
  J(r) \le \frac{M(s)}{r} + \frac{2r}{s} J(s).
\end{equation}
If \(M(x) \le A x\) for all \(x > 0\) (upgraded from a small-\(x\) bound using \(M(x) \le (1+x)\int (1+E)^{-1}\,\dd\lambda\)), iterating the first inequality \(n\) times gives \(J(r) \le 10 A + (4/5)^n (r^{-1} + 1)\int (1+E)^{-1}\,\dd\lambda \to 10 A\) as \(n \to \infty\). If instead \(J(r) \ge c_0\) and \(M(x) \le A x\), applying the second inequality in~\eqref{eq:dyadic-pair} at \((dr, r)\) with \(d = c_0/(40 A)\) gives \(M(r)/r \ge c_0 d / 2\), completing~(1).

For~(2), if \(c x \le M(x) \le C x\) near \(0\), subtracting the bounds at \(a r\) and \(b r\) gives~\eqref{eq:wide-bands} whenever \(C a < c b\). Conversely, if \(\mathrm{Band}_\lambda(a, b; r) \asymp 1\) for a single pair \(0 < a < b\), then writing \(\rho = a/b \in (0, 1)\) and summing the geometric partition \((0, br] = \bigsqcup_{k \ge 0} (\rho^{k+1} b r, \rho^k b r]\) yields two-sided linear bounds on \(M(br)\), hence~\eqref{eq:intro-BM4}.
\end{proof}

To pass from two-sided bounds to exact scaling limits (including \(\sigma = 0\)) without invoking classical Stieltjes--Laplace Tauberian machinery~\cite{Karamata1931,BGT1987} or weak compactness of measures, we compactify \(u = E/r \in (0,\infty)\) into the unit interval \([0,1]\).

\begin{theorem}[Compactified weak scaling and single-band limits]\label{thm:scaling}
Let \(\lambda\) be admissible and let \(\sigma \in \R\). At \(D = 0\), the following are equivalent:
\begin{enumerate}
  \item \(\lim_{r\downarrow 0} F_r(0)/r = \sigma\) (equivalently \(J(r) \to \pi\sigma/2\));
  \item \(\lim_{r\downarrow 0} \mathrm{Band}_\lambda(a, b; r) = \sigma\) for some (equivalently, every) fixed \(0 \le a < b\);
  \item for every continuous compactly supported function \(g : \R \to \R\),
  \begin{equation}\label{eq:weak-scaling}
    \lim_{r\downarrow 0} \frac{1}{r} \int g(E/r)\,\dd\lambda(E) = \sigma \int_0^\infty g(u)\,\dd u.
  \end{equation}
\end{enumerate}
Moreover, when~\textup{(1)} holds,~\eqref{eq:weak-scaling} extends to every continuous \(g : \R \to \R\) satisfying \(\lim_{u\to\infty}(1+u^2)g(u) = 0\). Finally, if on some interval \((0, a]\) (\(a > 0\)) the entire restricted measure \(\lambda|_{(0,a]}\) has a nonnegative Lebesgue density \(f\) with \(\lim_{E\downarrow 0} f(E) = \sigma\), then~\textup{(1)--(3)} hold.
\end{theorem}

\begin{proof}
Set \(z(u) = (1 + u^2)^{-1} \in (0, 1]\) and define the bounded linear functional
\[
  A_\lambda(r; \varphi) = \int K_r(E)\,\varphi\bigl(z(E/r)\bigr)\,\dd\lambda(E),
  \qquad \varphi \in C([0,1]),
\]
with reference value \(A_{\mathrm{Leb}}(1; \varphi) = \int_0^\infty (1+u^2)^{-1}\varphi(z(u))\,\dd u\) (so \(A_{\mathrm{Leb}}(1; 1) = \pi/2\)). Notice that for any \(c > 0\), the algebraic identity
\[
  A_\lambda\Bigl(r; x \mapsto \frac{1}{1 + c x}\Bigr) = \frac{J(\sqrt{1+c}\,r)}{\sqrt{1+c}}
\]
transfers convergence \(J(r) \to \pi\sigma/2\) directly to the resolvent family \(\varphi_c(x) = (1 + c x)^{-1}\). Because \(x \mapsto x^n/(1 + c x)\) converges uniformly to \(x^n\) on \([0,1]\) as \(c \downarrow 0\) and satisfies the recursion
\[
  \frac{x^{n+1}}{1 + c x} = \frac{1}{c}\left(x^n - \frac{x^n}{1 + c x}\right),
\]
induction on \(n \ge 0\) establishes \(A_\lambda(r; \varphi) \to \sigma A_{\mathrm{Leb}}(1; \varphi)\) for all polynomials \(\varphi\), and Weierstrass polynomial approximation extends this to all \(\varphi \in C([0,1])\) using only the uniform bound \(\abs{A_\lambda(r; \varphi_1 - \varphi_2)} \le J(r)\norm{\varphi_1 - \varphi_2}_\infty\).

Given any continuous \(g : \R \to \R\) with \((1+u^2)g(u) \to 0\) as \(u \to \infty\) (in particular any \(g \in C_c(\R)\)), the lift \(\varphi(x) = g(\sqrt{1/x - 1})/x\) (set to \(0\) at \(x = 0\)) belongs to \(C([0,1])\) and satisfies \(K_r(E)\varphi(z(E/r)) = g(E/r)/r\) for all \(E > 0\); this gives \((1) \Rightarrow (3)\) and the decaying-test extension. Approximating the indicator of \((0, b]\) from above and below by continuous piecewise-linear ramps yields \(M(r)/r \to \sigma\) from~(3) and hence all band limits in~(2). Conversely, if \(\mathrm{Band}_\lambda(a, b; r) \to \sigma\) for one fixed pair \(0 \le a < b\), geometric summation across \((a/b)^k\) (when \(a > 0\)) yields \(M(r)/r \to \sigma\), which implies \(M(x) \le C x\) for all \(x > 0\); applying Tonelli's theorem and substituting \(E = r u\) yields
\[
  J(r) = \int_0^\infty \frac{2 r E}{(E^2 + r^2)^2} M(E)\,\dd E
  = \int_0^\infty \frac{2 u}{(1 + u^2)^2}\,\frac{M(r u)}{r}\,\dd u,
\]
with integrable majorant \(2 C u^2/(1 + u^2)^2\), so dominated convergence recovers \(J(r) \to \sigma\int_0^\infty 2u^2(1+u^2)^{-2}\,\dd u = \pi\sigma/2\), proving \((2) \Rightarrow (1)\). Finally, if \(\dd\lambda = f\,\dd E\) on \((0, a]\) with \(f(E) \to \sigma\), direct integration gives \(M(r)/r = r^{-1}\int_0^r f(E)\,\dd E \to \sigma\), establishing the final density criterion.
\end{proof}

\subsection{Imaginary-time Peierls pulse growth}\label{subsec:optical-pulse}

For an admissible measure \(\lambda\) and \(D \ge 0\), the rectangular Peierls pulse functional \(W(\tau)\) in~\eqref{eq:intro-W} links the Matsubara frequency integral directly to an energy integral.

\begin{theorem}[Logarithmic Peierls pulse growth]\label{thm:pulse}
Let \(\lambda\) be admissible and \(D \ge 0\).
\begin{enumerate}
  \item For every \(\tau \ge 0\), both integrands in~\eqref{eq:intro-W} are integrable and the two expressions are equal.
  \item At \(D = 0\) and every \(r > 0\), setting \(T_\lambda(r) = \int_r^\infty F_\nu(0)\,\nu^{-2}\,\dd\nu\),
  \begin{equation}\label{eq:pulse-cutoff}
    \left\lvert W(1/r) - \frac{2}{\pi} T_\lambda(r) \right\rvert \le 2\,\frac{F_r(0)}{r}.
  \end{equation}
  \item Let \(D = 0\) and \(l, u \in \R\). If \(l \le F_r(0)/r \le u\) holds eventually as \(r \downarrow 0\), then there exists \(C > 0\) such that for all \(\tau \ge 2\),
  \begin{equation}\label{eq:log-exact}
    \frac{2 l}{\pi}\log\tau - C \le W(\tau) \le \frac{2 u}{\pi}\log\tau + C.
  \end{equation}
  If instead \(F_r(0)/r\) satisfies the asymptotic envelope condition \(l - \varepsilon \le F_r(0)/r \le u + \varepsilon\) eventually for every \(\varepsilon > 0\), then~\eqref{eq:log-exact} holds with \((l, u)\) replaced by \((l - \varepsilon, u + \varepsilon)\) and a constant \(C_\varepsilon > 0\). Moreover, exact endpoints \((l, u)\) with a bounded remainder hold whenever there exist \(s > 0\) and an integrable function \(e\) on \((0, s]\) with \(l/x - e(x) \le F_x(0)/x^2 \le u/x + e(x)\) on \((0, s]\).
  \item Under condition~\eqref{eq:intro-BM4} (at \(D = 0\)),~\eqref{eq:intro-log} holds with \(\sigma_- > 0\); whenever \(F_r(0)/r \to \sigma\), \(W(\tau)/\log\tau \to 2\sigma/\pi\).
\end{enumerate}
\end{theorem}

\begin{proof}
For~(1), Fourier inversion evaluates \(\int_0^\infty (1 - \cos(\nu\tau))/(E^2 + \nu^2)\,\dd\nu = \pi(1 - \ee^{-\tau E})/(2E)\) for \(E > 0\) and \(\int_0^\infty (1 - \cos(\nu\tau))\,\nu^{-2}\,\dd\nu = \pi\tau/2\); nonnegative Tonelli--Fubini interchange verifies joint integrability and proves~\eqref{eq:intro-W}.

For~(2), Fubini's theorem gives \(T_\lambda(r) = \int R_r(E)\,\dd\lambda(E)\) with \(R_r(E) = \frac{2}{\pi E}\arctan(E/r)\). Comparing \(w(r^{-1}, E) = (1 - \ee^{-E/r})/E\) with \(R_r(E)\) pointwise shows \(\abs{w(r^{-1}, E) - R_r(E)} \le 2 K_r(E)\) for all \(E > 0\) (using \(0 \le w, R_r \le 1/r \le 2K_r\) on \(E \le r\) and \(0 \le E^{-1} - w, E^{-1} - R_r \le r/E^2 \le 2 K_r\) on \(E \ge r\)); integrating against \((2/\pi)\,\dd\lambda\) gives~\eqref{eq:pulse-cutoff}.

For~(3) and~(4), for \(\tau \ge 1/s\), integrating the bounds on \(F_x(0)/x^2\) over \([\tau^{-1}, s]\) evaluates \(T_\lambda(\tau^{-1}) - T_\lambda(s) = \int_{1/\tau}^s F_x(0)/x^2\,\dd x\), multiplying by \(2/\pi\) yields \((2/\pi) T_\lambda(\tau^{-1})\) up to \(O(1)\),~\eqref{eq:pulse-cutoff} bounds the discrepancy \(\abs{W(\tau) - (2/\pi) T_\lambda(\tau^{-1})}\) by \(2 F_{\tau^{-1}}(0)/\tau^{-1}\), and the bounded time interval \(2 \le \tau \le 1/s\) is absorbed into the additive constant \(C\). Under the Dini-type hypothesis \(l/x - e(x) \le F_x(0)/x^2 \le u/x + e(x)\) with \(e \in L^1((0, s])\), integrating over \([r, 2r]\) and using the elementary comparison \(F_r(0)/(2r)\log 2 \le T_\lambda(r) - T_\lambda(2r)\) first recovers a uniform upper bound on \(F_r(0)/r\), controlling the cutoff error \(2 F_r(0)/r\) and establishing~\eqref{eq:log-exact} verbatim.
\end{proof}

Four explicit constructions show that the distinctions made in Theorems~\ref{thm:optical-main}--\ref{thm:pulse} are sharp.

\begin{proposition}[Atomic separation and unbounded logarithmic remainders]\label{prop:atomic}
At \(D = 0\), the following explicit optical measures separate condition~\eqref{eq:intro-BM4}, slope convergence, absolute continuity, and bounded logarithmic remainders:
\begin{enumerate}
  \item \emph{Dyadic atoms:} The purely atomic probability measure \(\lambda_{\mathrm{dyad}} = \sum_{n=1}^\infty 2^{-n}\delta_{2^{-n}}\) is admissible, singular to Lebesgue measure, and satisfies~\eqref{eq:intro-BM4}, yet assigns zero mass to every narrow band \((2^{-n}, \tfrac{3}{2}\cdot 2^{-n}]\) (\(n \ge 0\)) and has no limiting Matsubara slope \(\lim_{r\downarrow 0} F_r(0)/r\). Furthermore, its normalized optical pulse ratio \(B_a(t) = \frac{\pi[W(at) - W(t)]}{2\log a}\) telescopes identically to \(B_2(t) = (1 - \ee^{-t})/\log 2 \to 1/\log 2\) for all \(t > 0\), whereas \(B_3(t)\) has no limit as \(t \to \infty\).
  \item \emph{Reciprocal-integer atoms:} The purely atomic probability measure \(\lambda_{\mathrm{rec}} = \sum_{n=1}^\infty \bigl(\tfrac{1}{n} - \tfrac{1}{n+1}\bigr)\delta_{1/n}\) is admissible and singular to Lebesgue measure, yet satisfies \(\lim_{r\downarrow 0} F_r(0)/r = 1\) and \(\lim_{r\downarrow 0}\mathrm{Band}_{\lambda_{\mathrm{rec}}}(a, b; r) = 1\) for every \(0 \le a < b\).
  \item \emph{Log-log pulse remainder:} For each \(a \in \{-1, +1\}\), the finite absolutely continuous measure \(\dd\lambda_a(E) = \bigl(1 + a/\log(1/E)\bigr)\,\ind{(0, \ee^{-2}]}(E)\,\dd E\) is admissible and satisfies \(\lim_{r\downarrow 0} F_r(0)/r = 1\), yet there exists \(C > 0\) such that eventually
  \begin{equation}\label{eq:loglog-error}
    \left\lvert W(\tau) - \frac{2}{\pi}\bigl(\log\tau + a\log\log\tau\bigr)\right\rvert \le C,
  \end{equation}
  so \(a\bigl(W(\tau) - (2/\pi)\log\tau\bigr) \to +\infty\) as \(\tau \to \infty\).
\end{enumerate}
\end{proposition}

\begin{proof}
For \(\lambda_{\mathrm{dyad}}\), \(M(r) = \sum_{2^{-n}\le r} 2^{-n}\) satisfies \(r/2 \le M(r) \le 2r\) for \(r \le 1/2\), giving~\eqref{eq:intro-BM4}, while the empty bands \((2^{-n}, \tfrac{3}{2} 2^{-n}]\) violate~\eqref{eq:intro-band} and rule out a slope limit. Evaluating \(H(t) = \int E^{-1}(1 - \ee^{-tE})\,\dd\lambda_{\mathrm{dyad}} = \sum_{n=1}^\infty (1 - \ee^{-2^{-n}t})\) yields the telescoping identity \(H(2t) - H(t) = 1 - \ee^{-t}\), so \(B_2(t) = (1-\ee^{-t})/\log 2 \to 1/\log 2\); if \(B_3(t)\) also converged, Theorem~\ref{thm:optical-dilations} below (using \(\log 2/\log 3 \notin \mathbb{Q}\)) would force convergence of \(F_r(0)/r\), a contradiction.

For \(\lambda_{\mathrm{rec}}\), \(M(r) = 1/\lceil 1/r\rceil = r + O(r^2)\) gives \(M(r)/r \to 1\), so Theorem~\ref{thm:scaling} forces slope and band convergence to \(1\) despite countable support.

For \(\lambda_a\), the density \(1 + a/\log(1/E) \in [0, 2]\) on \((0, \ee^{-2}]\) tends to \(1\) as \(E \downarrow 0\), giving \(F_r(0)/r \to 1\) by Theorem~\ref{thm:scaling}. Comparing \(W(1/r)\) with \((2/\pi)\int_{(r, \ee^{-2}]} E^{-1}\,\dd\lambda_a(E)\) (with error at most \(2 F_r(0)/r \le 4\) for small \(r\)) and evaluating the explicit antiderivative \(\log E - a\log(-\log E)\) of \((1 + a/(-\log E))/E\) yields~\eqref{eq:loglog-error}.
\end{proof}

\section{Lattice Locality without Logarithmic Losses}\label{sec:locality}

We now turn to Layer~2: zero-temperature thermodynamic limits of square-torus Hamiltonians with uniformly bounded, finite-range, charge-conserving local terms. We first formulate the concrete lattice models and finite-volume Ward and Lieb--Robinson identities, then pass through an abstract analytic-disk layer, and finally introduce tangent-subtracted short-time windows and weighted half-disk barriers to eliminate all logarithmic losses.

\subsection{Square-torus tensor products and finite-volume identities}\label{subsec:square-models}

\begin{definition}[Square-torus tensor-product models and thermodynamic limits]\label{def:square}
For integers \(L \ge 0\) and \(d \ge 1\), let \(\Lambda_L = (\Z/(L+1)\Z)^2\) be the periodic square torus of side \(L+1\), volume \(V = (L+1)^2\), and periodic taxicab distance \(\dist_1(a, b)\), and let \(\Omega_{L,d} = \{0, \dots, d-1\}^{\Lambda_L}\) be the tensor-product configuration basis. A family of Hermitian matrices \(\{T_a\}_{a\in\Lambda_L}\) on \(\C^{\Omega_{L,d}}\) and diagonal on-site charges \(n_z : \{0, \dots, d-1\} \to \R\) form a \emph{finite-range charge-conserving local interaction} with \(N\) distinct offsets \(u_1, \dots, u_N \in \Lambda_L\), range \(R \in \Nat\), and bound \(B > 0\) if:
\begin{enumerate}
  \item \(\dist_1(0, u_b) \le R\) for every \(b \in \{1, \dots, N\}\);
  \item \(\abs{n_z(m)} \le B\) for all \(z \in \Lambda_L\) and \(m \in \{0, \dots, d-1\}\);
  \item for every anchor \(a \in \Lambda_L\), \(T_a = T_a^\dagger\), \(\norm{T_a}_{\mathrm{op}} \le B\), \(T_a\) commutes with the total diagonal charge \(\sum_{z\in\Lambda_L} \hat{n}_z\), and \(T_a\) acts as the identity outside the translated support \(\{a + u_b : 1 \le b \le N\}\).
\end{enumerate}
No translation invariance, weak-coupling condition, or spectral gap is assumed; local matrices may vary arbitrarily with anchor \(a\) and volume \(L\) subject to these uniform bounds.

A finite-volume data tuple \((L, N, d, R, B, K, s, j)\) is a \emph{finite-volume square-torus model} if \(H = \sum_{a\in\Lambda_L} T_a\) admits a \emph{ground eigenbasis} \((U, E, \psi)\) (an orthonormal eigenbasis \(U\) with nonnegative eigenvalues \(E_k \ge 0\) and a unit ground eigenvector \(\psi\) with \(H\psi = 0\); degeneracy permitted), and the volume-normalized diamagnetic contact \(K\), positive-energy current spectrum \(j\), and positive-energy density spectra \(s_p\) are formed as follows. Writing \(x(z) \in [-\lfloor(L+1)/2\rfloor, \lfloor(L+1)/2\rfloor]\) for the signed minimal-magnitude longitudinal coordinate of \(z \in \Lambda_L\), define the local bond currents \(Y_{a,b} = \ii [T_a, \hat{n}_{a+u_b}]\), the divided Peierls phase
\begin{equation}\label{eq:vertex}
  v_\xi(z) = \begin{cases} (\ee^{\ii \xi z} - 1)/z, & z \ne 0,\\ \ii\xi, & z = 0,\end{cases}
\end{equation}
the longitudinal current \(Z_p = \sum_{a,b} \ee^{\ii x(a) p} v_{x(u_b)}(p)\,Y_{a,b}\), the diamagnetic contact
\begin{equation}\label{eq:contact}
  K(z) = \frac{1}{V} \sum_{a,b,c} \bigl(-\ii\, v_{x(u_b)}(z)\, v_{-x(u_c)}(z)\bigr)\,\ip{\psi}{[\hat{n}_{a+u_c}, Y_{a,b}]\psi},
  \qquad K = \RePart K(0),
\end{equation}
and the diagonal Fourier density \(\rho_p = \sum_{z\in\Lambda_L} \ee^{\ii x(z) p}\hat{n}_z\). For any pair of amplitude vectors \(\alpha, \beta \in \C^{\Omega_{L,d}}\), let \(\mathcal{L}_{E,V}(\alpha, \beta)\) be the strictly positive-energy pushforward measure
\begin{equation}\label{eq:lines}
  \mathcal{L}_{E,V}(\alpha, \beta)
  = \frac{1}{2V} \sum_{k:\, E_k > 0} \bigl(\abs{\alpha_k}^2 + \abs{\beta_k}^2\bigr)\,\delta_{E_k}.
\end{equation}
Then \(j = \mathcal{L}_{E,V}(U^\dagger Z_0\psi, U^\dagger Z_0^\dagger\psi)\) and \(s_p = \mathcal{L}_{E,V}(U^\dagger\rho_p\psi, U^\dagger\rho_p^\dagger\psi)\).

Finally, a triple \((s, j, K)\) is a \emph{square-torus thermodynamic limit} if there exists a sequence of finite-volume square-torus models with \(L_i \to \infty\) and fixed \((N, d, R, B)\) (\(B > 0\)) such that \(k_i \to K\), \(J_i \Rightarrow j\) weakly against bounded continuous functions on \(\R\) to a finite measure supported on \([0,\infty)\), and for every \(p \in (0, 1]\), \(S_i(\lfloor p / \Delta_i\rfloor \Delta_i) \Rightarrow s_p\) weakly against bounded continuous functions to a finite measure on \([0,\infty)\), where \(\Delta_i = 2\pi/(L_i+1)\). Although finite-volume exact zero modes are already excluded by~\eqref{eq:lines}, positive-energy lines can collapse to \(E = 0\) in the weak limit; we re-restrict to strictly positive energies after the volume limit: \(j_+ = j|_{(0,\infty)}\) and \(S_p = s_p|_{(0,\infty)}\).
\end{definition}

For any positive-energy \emph{inelastic} spectral measure \(\mu_S\) (meaning \(\mu_S((-\infty, 0]) = 0\), finite total weight \(S_0 = \mu_S((0,\infty)) < \infty\), and finite first moment \(m_1 = 2\int E\,\dd\mu_S < \infty\)), we write \(\chi_{\mu_S}(\ii\nu) = 2\int E/(\nu^2 + E^2)\,\dd\mu_S\), \(Y_\nu(\mu_S, p) = \nu^2 \chi_{\mu_S}(\ii\nu)/p^2\), \(X_{\ge b} = 2\int_{[b,\infty)} E^{-1}\,\dd\mu_S\), \(X = 2\int E^{-1}\,\dd\mu_S\) (when \(E^{-1} \in L^1(\mu_S)\)), and \(\extX = 2\int_{(0,\infty)} E^{-1}\,\dd\mu_S \in [0,\infty]\).

As in rigorous lattice Ward-identity constructions via Peierls substitution~\cite{Giuliani2012}, local charge conservation for each term \(T_a\) expresses the longitudinal current directly through the divided vertex~\eqref{eq:vertex}, even when a term transfers charge across several sites.

\begin{proposition}[Finite-volume spectral and Ward identities]\label{prop:finite-identities}
The following finite-volume spectral and operator identities hold:
\begin{enumerate}
  \item \emph{Eigenbasis and Ward identity:} Every Hermitian positive semidefinite matrix \(H\) with a unit zero eigenvector admits a ground eigenbasis \((U, E, \psi)\). For any diagonal probe \(q\), \(p \ne 0\), and \(\nu > 0\), the positive-energy density spectrum \(s_q = \mathcal{L}_{E,V}(U^\dagger q\psi, U^\dagger q^\dagger\psi)\) and divided-commutator current spectrum \(j_{q,p} = \mathcal{L}_{E,V}(U^\dagger (\ii/p)[H, q]\psi, U^\dagger (\ii/p)[H, q^\dagger]\psi)\) satisfy the \(f\)-sum rule \(\ip{\psi}{[q^\dagger, [H, q]]\psi} = V m_1(s_q)\) and the longitudinal Ward identity
  \begin{equation}\label{eq:box-ward}
    \frac{m_1(s_q)}{p^2} - \chi_{j_{q,p}}(\ii\nu) = \frac{\nu^2 \chi_{s_q}(\ii\nu)}{p^2}.
  \end{equation}
  For a Fourier charge \(q_i = \sum_y \phi(y)\, n_{iy}\) and a decomposition \(H = \sum_e P_e\) with bounded row sum \(\sum_{e,j}\abs{(P_e)_{ij}} \le C V\), charge conservation, and the property that for every nonzero entry \((P_e)_{ij} \ne 0\) there exist \(\abs{u} = 1\) and coordinates \(x_y \in \R\) with \(\phi(y) = u\ee^{\ii p x_y}\) on all sites where \(n_{iy} \ne n_{jy}\) obeying \(\sum_y \abs{x_y}\abs{n_{iy} - n_{jy}} \le R\), one has \(m_1(s_q) \le C R^2 p^2\). If \(C \ge 0\) and a sequence of measures \(S_n\) is eventually inelastic with \(m_1(S_n) \le C p_n^2\) (\(p_n \to p\)) and converges weakly to a finite measure \(s\) supported on \([0, \infty)\), then \(s|_{(0,\infty)}\) is inelastic with \(m_1(s|_{(0,\infty)}) \le C p^2\).
  \item \emph{Retarded Laplace transform and Peierls representation:} For any matrix \(T\) and ground eigenbasis \((H, U, E, \psi)\), let
  \begin{equation}\label{eq:current-time}
    \mathcal{C}_T(t) = \frac{1}{2V}\Bigl(\ip{\psi}{[\ii T^\dagger, \ee^{\ii t H} T \ee^{-\ii t H}]\psi}
      + \ip{\psi}{[\ii T, \ee^{\ii t H} T^\dagger \ee^{-\ii t H}]\psi}\Bigr).
  \end{equation}
  Then \(\int_0^\infty \ee^{-\nu t}\mathcal{C}_T(t)\,\dd t = -\chi_{\mathcal{L}_{E,V}(U^\dagger T\psi, U^\dagger T^\dagger\psi)}(\ii\nu)\) for all \(\nu > 0\). Whenever each local term \(T_a\) satisfies both local charge conservation \([T_a, \sum_b Q_{a,b}] = 0\) and support localization \([T_a, \rho_p - \sum_b \ee^{\ii p(x_a + u_{a,b})} Q_{a,b}] = 0\) relative to \(q = \rho_p\) at momentum \(p \ne 0\),
  \begin{equation}\label{eq:peierls-ward}
    K(p) + \int_0^\infty \ee^{-\nu t}\,\mathcal{C}_{Z_p}(t)\,\dd t = \frac{\nu^2 \chi_{s_q}(\ii\nu)}{p^2}.
  \end{equation}
  \item \emph{Elementary spectral rules and commutator bounds:} For any inelastic measure \(\mu_S\) and \(p \ne 0\), \(\nu, b > 0\),
  \begin{equation}\label{eq:spectral-rules}
    \begin{aligned}
      \int_0^\infty \chi_{\mu_S}(\ii\nu)\,\dd\nu &= \pi S_0(\mu_S),
      \qquad
      0 \le Y_\nu(\mu_S, p) \le \frac{m_1(\mu_S)}{p^2}, \\
      X_{\ge b}(\mu_S) &\le p^2\left(\frac{1}{b^2} + \frac{1}{\nu^2}\right) Y_\nu(\mu_S, p),
    \end{aligned}
  \end{equation}
  \(Y_\nu(\mu_S, p)\) is nondecreasing in \(\nu > 0\), and when \(E^{-1} \in L^1(\mu_S)\), \(4 S_0(\mu_S)^2 \le p^2\,Y_\nu(\mu_S, p)(X + m_1/\nu^2)\). More generally, for any measurable spectral pair \((E, A, B)\) over a measure space \((\Omega, m)\) whose positive-energy pushforward spectra \(\nu_A, \nu_B\) are inelastic with \(E^{-1} \in L^1(\nu_B)\), the positive-energy projected commutator \(\mathrm{comm}_+(A, B) = 2\int_{\{E > 0\}} \ImPart(\overline{A} B)\,\dd m\) obeys
  \begin{equation}\label{eq:comm-bound}
    \abs{\mathrm{comm}_+(A, B)}^2 \le p^2\,Y_\nu(\nu_A, p)\left(X(\nu_B) + \frac{m_1(\nu_B)}{\nu^2}\right).
  \end{equation}
  In a finite eigenbasis with Hermitian matrices \(A, B\), subtracting the zero-energy projection \(z_0 = 2\sum_{E_k=0}\ImPart(\overline{(U^\dagger A\psi)_k}(U^\dagger B\psi)_k)\) bounds \(\abs{\ip{\psi}{[A,B]\psi} - \ii z_0}^2\) by the right-hand side of~\eqref{eq:comm-bound}; a one-point spectral-amplitude example (\(E = 0\), \(A = 1\), \(B = \ii\)) has \(\nu_A = \nu_B = 0\) and full overlap \(2\), proving that zero-energy subtraction is unavoidable.
\end{enumerate}
\end{proposition}

\begin{proof}[Proof outline]
Expanding \(H = U\operatorname{diag}(E)U^\dagger\) with \(H\psi = 0\) writes \(V m_1(s_q) = \sum_{E_k > 0} E_k(\abs{\alpha_k}^2 + \abs{\beta_k}^2)\) and \(V \chi_{j_{q,p}}(\ii\nu) = p^{-2}\sum_{E_k > 0} E_k^3(\nu^2 + E_k^2)^{-1}(\abs{\alpha_k}^2 + \abs{\beta_k}^2)\) (the factor \(1/(2V)\) in~\eqref{eq:lines} cancels the factor \(2\) in \(\chi\)), whence \(E_k - E_k^3/(\nu^2 + E_k^2) = \nu^2 E_k/(\nu^2 + E_k^2)\) gives~\eqref{eq:box-ward}. For~\eqref{eq:peierls-ward}, support localization \([T_a, \rho_p - \sum_b \ee^{\ii p(x_a + u_{a,b})} Q_{a,b}] = 0\) and local charge conservation \([T_a, \sum_b Q_{a,b}] = 0\) cancel the constant phase \(\ee^{\ii x(a) p}\) in \([T_a, \rho_p] = \sum_b \ee^{\ii x(a)p}(\ee^{\ii u_{a,b}p} - 1)[T_a, Q_{a,b}] = -\ii p \sum_b \ee^{\ii x(a)p} v_{u_{a,b}}(p) Y_{a,b}\), identifying the divided commutator with \(Z_p\) and the ground-state expectation of the double commutator with \(V p^2 K(p)\). Equation~\eqref{eq:spectral-rules} follows from \(\int_0^\infty 2E/(\nu^2+E^2)\,\dd\nu = \pi\) and \(E^{-1}\ind{[b,\infty)} \le (b^{-2} + \nu^{-2}) E\nu^2/(\nu^2+E^2)\), while~\eqref{eq:comm-bound} is Cauchy--Schwarz applied to \(\overline{A}B = (\sqrt{E\nu^2/(\nu^2+E^2)}\overline{A})(\sqrt{(\nu^2+E^2)/(E\nu^2)}B)\).
\end{proof}

\subsection{Lieb--Robinson propagation and analytic-disk bounds}\label{subsec:localdisk}

Given an admissible optical measure \(\lambda\) and an \emph{inelastic density family} \(S = \{S_p\}_{p\in(0,1]}\) (meaning each \(S_p\) is inelastic), define the signed-momentum longitudinal response evenly across \(p \in [-1, 1]\) by
\begin{equation}\label{eq:signed-response}
  Y_\nu(0) = F_{\lambda, 0}(\nu),
  \qquad
  Y_\nu(p) = \frac{\nu^2 \chi_{S_{\abs{p}}}(\ii\nu)}{p^2} \quad (p \ne 0).
\end{equation}
To connect real-space locality to complex-momentum analyticity, we prove a self-contained finite-speed commutator bound in any unital \(C^*\)-algebra using commutativity-graph neighborhoods \(N_i\) (cf.~\cite{Wang2020}).

\begin{proposition}[Finite-speed propagation and analytic disk]\label{prop:lr-disk}
Short-range generators induce finite-speed propagation and complex-momentum analyticity as follows:
\begin{enumerate}
  \item \emph{\(C^*\)-algebra Lieb--Robinson bound:} Let \(\iota\) be a finite index set, let \(\{X_i\}_{i\in\iota}\) be skew-adjoint elements (\(X_i^* = -X_i\)) of a unital \(C^*\)-algebra with \(\norm{X_i} \le J\) (\(J > 0\)), \(B\) an element with \(\norm{B} \le J\), \(P \subseteq \iota\) a finite set, \(N_i \subseteq P\) neighborhoods of size \(\abs{N_i} \le L\) (\(L > 0\)) such that \([X_i, X_j] = 0\) for all \(j \in P \setminus N_i\), and \(d : \iota \to \R\) a distance function with \([X_i, B] = 0\) whenever \(d_i > 0\) and \(d_i \le d_j + R\) for \(j \in N_i\). Writing \(G = \sum_{j\in P} X_j\) and \(v = 2 J L \ee^R\), for all \(t \ge 0\) and \(i \in \iota\),
  \begin{equation}\label{eq:lr}
    \bigl\lVert [X_i,\, \ee^{t G} B \ee^{-t G}] \bigr\rVert \le 2 J^2 \min\bigl(1,\, \ee^{v t - d_i}\bigr).
  \end{equation}
  \item \emph{Reduction to an analytic disk:} For \(a, C, v > 0\), any retarded distance-shell expansion with linear planar shell counts \(d(r) \le C(r+1)\) (including thermodynamic limits of short-range generators) induces an even holomorphic continuation \(f_\nu(z)\) of \(x \mapsto Y_\nu(a\nu x)\) on the closed unit disk \(\abs{z} \le 1\) satisfying \(\sup_{\abs{z}\le 1}\abs{f_\nu(z)} \le A \nu^{-3}\) for all sufficiently small \(\nu > 0\), with \(A = C + 2C^3/a^2\) (we call this the \emph{local analytic-disk hypothesis} with parameters \((a, A)\)). Every square-torus thermodynamic limit inherits an abstract closed-system torus-limit structure with uniform planar shell counts \(O(V(m+1))\) and pair locality; paired with two-sided positive infrared bounds \((K - \chi_j(\ii\nu))/\nu \asymp 1\) as \(\nu \downarrow 0\), this forces \(K = 2\int E^{-1}\,\dd j_+\), \(D = 0\), admissibility and finiteness of \(\dd\lambda = (\pi/E)\,\dd j_+\), \(m_1(S_p) \le C^2 p^2\) on \((0, 1]\), and the local analytic-disk hypothesis with parameters \((a, C^2 + 2 C^3/a^2)\).
\end{enumerate}
\end{proposition}

\begin{proof}[Proof outline]
For~(1), define the moving-frame vector \(F_i(t) = \ee^{d_i}\,\ee^{-t G_i}[X_i, \ee^{t G} B \ee^{-t G}]\ee^{t G_i}\) where \(G_i = \sum_{j \in P\setminus N_i} X_j\) commutes with \(X_i\). Since conjugation by skew-adjoint exponentials is isometric, \(\norm{F_i(t)} = \ee^{d_i}\norm{[X_i, \ee^{tG}B\ee^{-tG}]}\), \(\norm{F(0)}_\infty \le 2 J^2\) (as \([X_i, B] = 0\) for \(d_i > 0\)), and differentiating yields \(F_i'(t) = \ee^{d_i}\ee^{-tG_i}[X_i, [\sum_{j\in N_i} X_j, \ee^{tG}B\ee^{-tG}]]\ee^{tG_i}\), whence \(\norm{F'(t)}_\infty \le 2 J L \ee^R \norm{F(t)}_\infty\); Gr\"onwall's inequality gives~\eqref{eq:lr}.

For~(2), for \(0 < \nu \le 2v\) the elementary inequality \(\min(1, \ee^{v x}) \le \ee^{\nu x/2}\) bounds \(\ee^{-\nu t}\min(1, \ee^{v(t - 8 a r)}) \le \ee^{-\nu t/2 - 4 a\nu r}\), so integrating over \(t > 0\) yields exponential shell decay \(\le (2/\nu)\ee^{-4a\nu r}\). Summing against \(d(r) \le C(r+1)\) gives uniform \(O(\nu^{-3})\) holomorphic extensions on \(\abs{z} < 2a\nu\); compactness and Schwarz estimates extract a holomorphic limit along converging real momenta, which is then even-symmetrized via \((g(z) + g(-z))/2\). Under two-sided infrared bounds \((K - \chi_j(\ii\nu))/\nu \asymp 1\), monotone convergence as \(\nu \downarrow 0\) yields \(K = 2\int E^{-1}\,\dd j_+\) and \(K - \chi_j(\ii\nu) = F_\nu(0)\).
\end{proof}

From any local analytic-disk hypothesis and an optical upper bound, an exponential upper half-disk barrier converts the coarse \(O(\nu^{-3})\) complex bound into quantitative real-momentum estimates with logarithmic factors \(\ell_x = 1 - \log x = \log(\ee/x)\).

\begin{theorem}[Analytic-disk bounds and dynamic exponent \(z = 2\)]\label{thm:spatial}
Let \(\lambda\) be admissible, let \(S = \{S_p\}_{p\in(0,1]}\) be an inelastic density family, and assume the local analytic-disk hypothesis with parameters \(a, A > 0\).
\begin{enumerate}
  \item \emph{Half-disk barrier and finite-momentum bootstrap:} If \(F_\nu(0)/\nu \le C\) eventually as \(\nu \downarrow 0\), then there exists \(K > 0\) such that eventually for all \(\abs{p} \le a\nu\),
  \begin{equation}\label{eq:log-momentum}
    \abs{Y_\nu(p)} \le K \nu \ell_\nu^2,
    \qquad
    \abs{Y_\nu(p) - F_\nu(0)} \le \frac{K p^2 \ell_\nu^4}{\nu}.
  \end{equation}
  \item \emph{Structure factor and static-weight bounds:} Under condition~\eqref{eq:intro-BM4} (at \(D = 0\)), for all sufficiently small \(\nu > 0\), \(Y_\nu(p) \to F_\nu(0) > 0\) as \(p \downarrow 0\) and \(\liminf_{p\downarrow 0} m_1(S_p)/p^2 \ge F_\nu(0)\); moreover~\eqref{eq:intro-S} holds, \(X_{\ge b}(p) \le K(p^3\ell_p^2/b^2 + p/\ell_p^2)\) eventually for all \(b > 0\) (so \(X_{\ge b(p)}(p) \to 0\) whenever \(b(p)/(p^{3/2}\ell_p) \to \infty\), yielding \(2\int_{(0, b(p))} E^{-1}\,\dd S_p \ge c/2\) eventually whenever \(E^{-1} \in L^1(S_p)\) and \(X(S_p) \ge c > 0\) eventually; and for every \(\varepsilon > 0\) there exists \(B > 0\) concentrating \(\extX(p)\) below \(B p^{3/2}\ell_p\) to error \(< \varepsilon\)). For every \(b, c > 0\) there exists \(d > 0\) such that for all sufficiently small \(\nu > 0\), every \(p \in (0, b\nu]\), and every admissible spectral pair \((E, A, B)\) with \(\nu_A = S_p\), \(\nu_B\) inelastic, \(E^{-1} \in L^1(\nu_B)\), and \(\abs{\mathrm{comm}_+(A, B)} \ge c p\), one has \(X(\nu_B) + m_1(\nu_B)/\nu^2 \ge d/(\nu\ell_\nu^2)\).
  \item \emph{Two-path dynamic exponent:} Assume condition~\eqref{eq:intro-BM4} at \(D = 0\), and suppose there exist a function \(\Phi : \R \to \R\), constants \(X, b, z > 0\), and exponents \(0 < d_1 < d_2 < \min(1, z)\) such that \(\chi(S_p, \ii p^{d_j}) / (X \Phi(p^{d_j}/(b p^z))) \to 1\) as \(p \downarrow 0\) for both \(j = 1, 2\). Then \(z = 2\), and whenever \(F_\nu(0)/\nu \to \sigma\), \(\lim_{y\to\infty} y\Phi(y) = \sigma/(b X)\).
  \item \emph{Closed-system and square-torus assembly:} Under the abstract closed-system limit structure of Proposition~\ref{prop:lr-disk}(2) together with two-sided infrared bounds \((K - \chi_j(\ii\nu))/\nu \asymp 1\) as \(\nu \downarrow 0\), setting \(\dd\lambda(E) = (\pi/E)\,\dd j_+(E)\) and \(S_p = s_p|_{(0,\infty)}\) assembles the cumulative optical bands, logarithmic pulse bounds, equal-time density lower bound~\eqref{eq:intro-S}, high-energy static susceptibility decay for \(b/(p^{3/2}\ell_p) \to \infty\), and strong-limit consequences (while combining Proposition~\ref{prop:lr-disk}(2) with~(1) supplies~\eqref{eq:log-momentum}); for a square-torus thermodynamic limit under the same two-sided infrared bounds, both~\eqref{eq:log-momentum} and all these consequences hold simultaneously.
\end{enumerate}
\end{theorem}

\begin{proof}[Proof outline]
For~(1), apply the maximum modulus principle on the upper half-disk \(\{|z| \le 1,\, \ImPart z \ge 0\}\) to \(f(z)\exp(-K(z^2 - 2\ii z))\) with \(K \ge 1\): since \(\RePart(z^2 - 2\ii z) = \abs{z}^2 + 2(\ImPart z)(1 - \ImPart z)\) is at least \(1\) on the upper semicircle and nonnegative on \([-1,1]\), while bounded by \(3\abs{z}\) near \(0\), evenness \(f(-z) = f(z)\) gives \(\abs{f(x) - f(0)} \le 2\ee^3 M (K x)^2\) for all \(\abs{x} \le 1\) whenever \(\sup_{\abs{z}\le 1}\abs{f} \le M\ee^K\) and \(\sup_{[-1,1]}\abs{f} \le M\). Iterating frequency monotonicity \(Y_\nu(p) \le Y_{\nu'}(p)\) at \(\nu' \asymp \nu\ell_\nu^2\) (specifically \(\nu' = B_0\nu\ell_\nu^2\) with \(B_0\) large enough to contract the ratio) closes~\eqref{eq:log-momentum}.

For~(2), integrating \(\chi(S_p, \ii\nu) = p^2 Y_\nu(p)/\nu^2\) over \([p\ell_p^3, \nu_0]\) in~\eqref{eq:spectral-rules} gives~\eqref{eq:intro-S}. For the static bound, taking \(\nu = p\ell_p^2\) in the second bound of~\eqref{eq:log-momentum} gives \(Y_\nu(p) \le F_\nu(0) + K p^2\ell_\nu^4/\nu \le (C + K)\nu\) (removing the extra \(\ell_\nu^2\) factor before substituting into~\eqref{eq:spectral-rules} to obtain \(K'(p^3\ell_p^2/b^2 + p/\ell_p^2)\)). For the probe bound, when \(b > a\), frequency monotonicity at \(\nu' = \max(1, b/a)\nu\) puts \(p \in (0, a\nu']\), whence~\eqref{eq:log-momentum} and~\eqref{eq:comm-bound} yield \(d/(\nu\ell_\nu^2)\).

For~(3), along each ray \(\nu = p^{d_j}\) (\(0 < d_j < 1\)),~\eqref{eq:log-momentum} bounds
\[
  \frac{\chi(S_p, \ii p^{d_j})}{p^{2 - d_j}} = \frac{Y_{p^{d_j}}(p)}{p^{d_j}}
\]
above and below by positive constants. Inverting \(y = p^{d_j}/(b p^z)\) shows \((by)^{(2-d_j)/(z-d_j)} X\Phi(y) \asymp 1\) as \(y \to \infty\) for both \(j = 1, 2\). Equality of the exponents \((2-d_1)/(z-d_1) = (2-d_2)/(z-d_2)\) with \(d_1 < d_2\) forces \(z = 2\), and then \((2-d_2)/(2-d_2) = 1\) gives \(y\Phi(y) \to \sigma/(bX)\).
\end{proof}

In contrast to the disordered Bose-glass--superfluid transition, where Fisher et al.~\cite{Fisher1989} argued for \(z = d\), Theorem~\ref{thm:spatial}(3) pins \(z = 2\) directly from~\eqref{eq:intro-BM4} and the two assumed scaling paths without assuming proximity to a phase transition or identifying static density response with thermodynamic compressibility.

\subsection{Tapered short-time windows and logarithm-free locality}\label{subsec:taper}

To eliminate the logarithmic factors \(\ell_\nu^2, \ell_\nu^4\) in~\eqref{eq:log-momentum}, and simultaneously drop the lower optical bound, on a microscopic square-torus thermodynamic limit, we truncate real time at \(T = R/\nu\) using a tangent-subtracted taper (Figure~\ref{fig:taper}).

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=0.96cm,y=0.96cm,>=Stealth,line cap=round,line join=round]
\begin{scope}
  \clip (1.05,0.85) rectangle (7.65,5.15);
  \fill[white] (1.05,0.85) rectangle (7.65,5.15);

  \draw[prlslate!65,densely dotted,line width=0.75pt] (7.05,0.85) -- (7.05,5.15);

  \draw[prlslate,densely dashed,line width=0.95pt,domain=0:3.3,samples=80]
    plot ({1.05 + 2.0*\x}, {0.85 + 4.0952*exp(-\x)});

  \draw[prlverm,densely dotted,line width=1.1pt,domain=0:3.3,samples=40]
    plot ({1.05 + 2.0*\x}, {0.85 + 4.0952*exp(-3)*(4 - \x)});

  \draw[prlblue,line width=1.35pt,domain=0:3.0,samples=80]
    plot ({1.05 + 2.0*\x}, {0.85 + 4.0952*(exp(-\x) - exp(-3)*(4 - \x))});

  \fill[prlblue] (7.05,0.85) circle (2.2pt);
  \fill[white] (7.05,{0.85 + 4.0952*exp(-3)}) circle (2.0pt);
  \draw[prlverm,line width=0.8pt] (7.05,{0.85 + 4.0952*exp(-3)}) circle (2.0pt);

  \draw[prlblue,line width=1.3pt] (3.10,4.62) -- (3.60,4.62);
  \node[anchor=west,font=\fontsize{6.6pt}{7.6pt}\selectfont,text=prlblue,inner sep=0pt]
    at (3.72,4.62) {\(h_R(u)\) (taper, \(R=3\))};
  \draw[prlslate,densely dashed,line width=0.95pt] (3.10,4.24) -- (3.60,4.24);
  \node[anchor=west,font=\fontsize{6.6pt}{7.6pt}\selectfont,text=prlslate,inner sep=0pt]
    at (3.72,4.24) {\(\ee^{-\nu u}\)};
  \draw[prlverm,densely dotted,line width=1.1pt] (3.10,3.86) -- (3.60,3.86);
  \node[anchor=west,font=\fontsize{6.6pt}{7.6pt}\selectfont,text=prlverm,inner sep=0pt]
    at (3.72,3.86) {tangent at \(\nu u = R\)};

  \node[anchor=south east,font=\fontsize{6.5pt}{7.5pt}\selectfont,text=prlblue]
    at (6.92,1.28) {\(h_R = h_R' = 0\)};
\end{scope}

\draw[black,line width=0.7pt] (1.05,0.85) rectangle (7.65,5.15);
\foreach \s in {0.5,1.0,1.5,2.0,2.5,3.0} {
  \draw[black,line width=0.55pt] ({1.05+2.0*\s},0.85) -- ({1.05+2.0*\s},0.98);
  \draw[black,line width=0.55pt] ({1.05+2.0*\s},5.15) -- ({1.05+2.0*\s},5.02);
}
\foreach \s in {0.25,0.75,1.25,1.75,2.25,2.75} {
  \draw[black,line width=0.4pt] ({1.05+2.0*\s},0.85) -- ({1.05+2.0*\s},0.93);
  \draw[black,line width=0.4pt] ({1.05+2.0*\s},5.15) -- ({1.05+2.0*\s},5.07);
}
\foreach \yv in {0.2,0.4,0.6,0.8,1.0} {
  \draw[black,line width=0.55pt] (1.05,{0.85+4.0952*\yv}) -- (1.18,{0.85+4.0952*\yv});
  \draw[black,line width=0.55pt] (7.65,{0.85+4.0952*\yv}) -- (7.52,{0.85+4.0952*\yv});
}
\foreach \yv in {0.1,0.3,0.5,0.7,0.9} {
  \draw[black,line width=0.4pt] (1.05,{0.85+4.0952*\yv}) -- (1.13,{0.85+4.0952*\yv});
  \draw[black,line width=0.4pt] (7.65,{0.85+4.0952*\yv}) -- (7.57,{0.85+4.0952*\yv});
}
\node[anchor=north west,font=\footnotesize\bfseries,inner sep=3.5pt] at (1.11,5.11) {(a)};

\node[below=2pt,font=\scriptsize] at (1.05,0.85) {\(0\)};
\node[below=2pt,font=\scriptsize] at (3.05,0.85) {\(1\)};
\node[below=2pt,font=\scriptsize] at (5.05,0.85) {\(2\)};
\node[below=2pt,font=\scriptsize] at (7.05,0.85) {\(3\)};
\node[font=\footnotesize] at (4.35,0.24) {Dimensionless time \(\nu u\)};
\node[left=2pt,font=\scriptsize] at (1.05,0.85) {\(0\)};
\node[left=2pt,font=\scriptsize] at (1.05,{0.85+4.0952*0.5}) {\(0.5\)};
\node[left=2pt,font=\scriptsize] at (1.05,{0.85+4.0952*1.0}) {\(1.0\)};
\node[rotate=90,font=\footnotesize] at (0.14,3.00) {Time window weight};

\node[anchor=north west,font=\footnotesize\bfseries,inner sep=0pt] at (8.55,5.11) {(b)};

\fill[prlbluefill] (9.75,2.55) -- (14.45,2.55) arc (0:180:2.35) -- cycle;
\draw[prlblue,line width=1.0pt] (14.45,2.55) arc (0:180:2.35);
\draw[black,line width=0.65pt,->] (9.15,2.55) -- (15.15,2.55);
\draw[black,line width=0.65pt,->] (12.10,1.18) -- (12.10,5.18);
\node[anchor=west,font=\scriptsize] at (15.16,2.55) {\(\RePart z\)};
\node[anchor=west,font=\scriptsize] at (12.16,5.10) {\(\ImPart z\)};

\fill[white] (12.10,1.35) circle (2.2pt);
\draw[prlverm,line width=0.95pt] (12.10,1.35) circle (2.2pt);
\node[anchor=west,font=\fontsize{6.5pt}{7.5pt}\selectfont,text=prlverm]
  at (12.22,1.34) {\(z = -\ii\nu\) (pole of \((\nu-\ii z)^{-1}\))};

\draw[prlpurple,densely dashed,line width=0.85pt] (12.40,2.55) arc (0:180:0.30);
\draw[prlpurple!80,line width=0.55pt,->] (12.78,3.26) -- (12.34,2.80);
\node[anchor=west,font=\fontsize{6.3pt}{7.3pt}\selectfont,text=prlpurple]
  at (12.34,3.52) {\(\abs{z} \le \tfrac{\nu}{4(k+1)}\)};

\fill[black] (12.10,2.55) circle (1.9pt);
\node[anchor=north east,font=\scriptsize] at (12.06,2.50) {\(0\)};
\fill[prlpurple] (12.27,2.55) circle (1.9pt);
\draw[prlpurple!80,line width=0.5pt,->] (12.78,2.14) -- (12.31,2.49);
\node[anchor=north west,font=\scriptsize,text=prlpurple,inner sep=1pt] at (12.78,2.20) {\(P(\nu)/d\)};
\node[anchor=north,font=\scriptsize] at (14.45,2.50) {\(1\)};
\node[anchor=north,font=\scriptsize] at (9.75,2.50) {\(-1\)};

\node[font=\fontsize{6.6pt}{7.6pt}\selectfont,text=prlblue] at (11.02,3.62) {\(g_k(z)/(\nu - \ii z)\)};

\draw[prlpurple,line width=0.9pt,->] (14.55,0.68) -- (9.65,0.68);
\node[above=2pt,font=\fontsize{6.4pt}{7.4pt}\selectfont,text=prlpurple]
  at (12.10,0.70) {Downward induction \(64\nu \to \nu\): \(P(\nu)\) to \(p = 0\)};
\end{tikzpicture}
\caption{Mechanism eliminating logarithmic losses and enabling reverse propagation from moving density paths.
\textbf{(a)}~The tangent-subtracted short-time window \(h_R(u) = \ee^{-\nu u} - \ee^{-R}(1 + R - \nu u)\) on \(0 \le \nu u \le R\) (shown for \(R = 3\), solid blue), compared with the bare Laplace exponential \(\ee^{-\nu u}\) (dashed slate) and its tangent line at \(\nu u = R\) (dotted vermilion). Because both \(h_R\) and \(h_R'\) vanish at \(u = R/\nu\), the transformed spectral kernel tracks the positive Matsubara weight \(E\nu^2/(\nu^2+E^2)\) to uniform relative error \((1+R)\ee^{-R}\) across all \(E > 0\).
\textbf{(b)}~Weighted upper half-disk barrier in normalized momentum coordinates \(z = p/d \in [-1,1]\), dividing each even increment \(g_k(z) = f_{k+1}(dz) - f_k(dz)\) by \(\nu - \ii z\) (whose reciprocal factor has a pole at \(z = -\ii\nu\), open circle, at least four times farther from the origin than the inner Schwarz disk \(\abs{z} \le \nu/(4(k+1))\), which contains the induction anchor \(P(\nu)/d\) for each fixed \(k\) and sufficiently small \(\nu\) depending on \(k\); the inner radius and anchor distance are schematically enlarged for legibility): telescoping over \(k \ge 0\) gives \(\abs{Y_\nu(p) - Y_\nu(0)} \le C_d M p^2/\nu\) with no logarithm, closing the downward frequency induction \(64\nu \to \nu\) from any moving path \(P(\nu) = o(\nu)\) back to \(p = 0\).}
\label{fig:taper}
\end{figure}

For \(R > 0\) and \(\nu > 0\), define on \(0 \le u \le R/\nu\) the nonnegative tapered window
\begin{equation}\label{eq:taper}
  h_R(u) = \ee^{-\nu u} - \ee^{-R}\bigl(1 + R - \nu u\bigr) \in [0, 1],
\end{equation}
which vanishes to second order at the cutoff \(u = R/\nu\): \(h_R(R/\nu) = 0\) and \(h_R'(R/\nu) = 0\). Direct integration by parts yields the exact spectral transform
\begin{equation}\label{eq:taper-transform}
  \begin{aligned}
    W_R(\nu, E) &:= E\,h_R(0) - E^2 \int_0^{R/\nu} h_R(u)\sin(E u)\,\dd u \\
    &\phantom{:}= \frac{E\nu^2}{\nu^2 + E^2}\left[1 - \ee^{-R}\left(\cos\frac{ER}{\nu} + \frac{\nu}{E}\sin\frac{ER}{\nu}\right)\right],
  \end{aligned}
\end{equation}
and since \(\abs{\cos\theta + \theta^{-1}R\sin\theta} \le 1 + R\) for every \(\theta = E R/\nu > 0\), the relative error is uniform across all positive energies \(E > 0\):
\begin{equation}\label{eq:taper-relative}
  \left\lvert W_R(\nu, E) - \frac{E\nu^2}{\nu^2 + E^2} \right\rvert
  \le (1 + R)\ee^{-R}\,\frac{E\nu^2}{\nu^2 + E^2}.
\end{equation}
Applying the finite-box Peierls Ward identity~\eqref{eq:peierls-ward} and grid compactness to the tapered response \(h_R(0) K(p) + \int_0^{R/\nu} h_R(u)\,\mathcal{C}_{Z_p}(u)\,\dd u\) yields, on a fixed radius \(d \in (0, 1]\) independent of \(\nu\) and without assuming any infrared optical bound yet:
\begin{enumerate}
  \item continuity \(Y_\nu(p) \to Y_\nu(0) := K - \chi_j(\ii\nu)\) as \(p \downarrow 0\) for all sufficiently small \(\nu > 0\) and passivity \(2\int E^{-1}\,\dd j_+ \le K\);
  \item for each sufficiently small \(\nu > 0\) and every \(R > 0\), an even holomorphic approximant \(f_R\) on the fixed disk \(\abs{z} \le d\) satisfying
  \begin{equation}\label{eq:short-approx}
    \sup_{\abs{z}\le d} \abs{f_R(z)} \le B \ee^{2 R/\nu},
    \qquad
    \abs{f_R(p) - Y_\nu(p)} \le (1 + R)\ee^{-R} Y_\nu(p)
    \quad (0 \le p \le d).
  \end{equation}
\end{enumerate}

\begin{lemma}[Weighted half-disk barrier and telescoping increments]\label{lem:weighted-barrier}
Suppose \(0 < d \le 1\), \(0 < \nu \le 1\), \(M \ge B > 0\), \(0 \le Y_\nu(p) \le M(\nu + p)\) for all \(p \in [0, d]\), and~\eqref{eq:short-approx} holds for all \(R > 0\). Then for every \(p \in [0, d]\),
\begin{equation}\label{eq:telescoped}
  \abs{Y_\nu(p) - Y_\nu(0)} \le C_d\,\frac{M p^2}{\nu},
  \qquad
  C_d := 1 + \frac{512\,\ee^3}{d^2} \sum_{k=0}^\infty (k + 1)^3 \ee^{-k} < \infty.
\end{equation}
\end{lemma}

\begin{proof}
Set \(f_0 \equiv 0\) and consider each increment \(g_k(z) = f_{k+1}(dz) - f_k(dz)\) on \(\abs{z} \le 1\) for \(k \ge 0\). By~\eqref{eq:short-approx} and \(d \le 1\), \(g_k\) is even, holomorphic on \(\abs{z} \le 1\), bounded on \([-1,1]\) by \(\rho_k M(\nu + \abs{x})\) with \(\rho_k = 4(k+1)\ee^{-k} \ge (k+2)\ee^{-(k+1)} + (k+1)\ee^{-k}\), and bounded on \(\abs{z} \le 1\) by \(2M\ee^{2(k+1)/\nu} \le \rho_k M \nu \ee^{K_k}\) with \(K_k = 4(k+1)/\nu \ge 1\). On the upper half-disk \(\{|z|\le 1,\, \ImPart z \ge 0\}\), the auxiliary function \(q_k(z) = g_k(z)/(\nu - \ii z)\) is holomorphic (its denominator vanishes only at \(z = -\ii\nu\) in the lower half-plane) and satisfies \(\abs{\nu - \ii z} \ge \nu\) on the upper half-disk and \(\abs{\nu - \ii x} \ge \max(\nu, \abs{x})\) on \([-1,1]\), so \(\abs{q_k(x)} \le 2\rho_k M\) on \([-1,1]\) and \(\abs{q_k(z)} \le 2\rho_k M \ee^{K_k}\) on the upper half-disk. Applying the half-disk barrier \(\exp(-K_k(z^2 - 2\ii z))\) to \(q_k\) and multiplying back by \(\abs{\nu - \ii z} \le 2\nu\) on \(\abs{z} \le 1/K_k \le \nu\) gives \(\abs{g_k(z)} \le 4\ee^3 \rho_k M \nu\) on \(\abs{z} \le 1/K_k\). For \(x = p/d \in [0, 1]\), when \(x < 1/K_k\), evenness (\(g_k'(0) = 0\)) and the Schwarz lemma on \(\abs{z} < 1/K_k\) give \(\abs{g_k(x) - g_k(0)} \le 8\ee^3 \rho_k M \nu (K_k x)^2\); when \(x \ge 1/K_k\), the real-axis bound together with \(1/K_k \le \nu\) gives directly
\[
  \abs{g_k(x) - g_k(0)} \le \rho_k M(2\nu + x) \le 3\rho_k M \nu (K_k x)^2 \le 8\ee^3 \rho_k M \nu (K_k x)^2.
\]
Hence in both regimes,
\[
  \abs{f_{k+1}(p) - f_{k+1}(0) - (f_k(p) - f_k(0))}
  \le \frac{512\,\ee^3}{d^2}(k+1)^3 \ee^{-k}\,\frac{M p^2}{\nu}.
\]
Summing over \(k \ge 0\) and letting \(k \to \infty\) (since \(f_k(p) \to Y_\nu(p)\) on \([0, d]\)) yields~\eqref{eq:telescoped}.
\end{proof}

Combining Lemma~\ref{lem:weighted-barrier} with the downward frequency induction proved in Section~\ref{subsec:reverse} yields Theorem~\ref{thm:nolog-spatial}: for a square-torus thermodynamic limit under an infrared upper bound alone, passivity and monotonicity force \(K = 2\int E^{-1}\,\dd j_+\),~\eqref{eq:intro-nolog} holds with no logarithm, and extending \(Y_\nu(p) \le M(\nu + p)\) to all \(\nu > 0\) via \(Y_\nu(p) \le m_1(S_p)/p^2 \le C^2\) gives \(X_{\ge b}(p) \le B_0(p^2/b + p^3/b^2)\) together with the logarithm-free commutator bound~\eqref{eq:intro-probe} for every \(\nu > 0\).

Finally, integrating~\eqref{eq:intro-nolog} above a cutoff \(r \ge p\) yields an exact comparison between the high-energy density weight \(s_p([r, \infty)) = S_p([r, \infty))\) and the zero-momentum pulse \(W(1/r)\).

\begin{theorem}[Uniform high-energy density weight comparison]\label{thm:ballistic}
Let \((s, j, K)\) be a square-torus thermodynamic limit satisfying the infrared upper bound \(\limsup_{\nu\downarrow 0}(K - \chi_j(\ii\nu))/\nu < \infty\), and set \(\dd\lambda = (\pi/E)\,\dd j_+\).
\begin{enumerate}
  \item There exists \(B > 0\) such that for all sufficiently small \(r > 0\) and every \(p \in (0, r]\),
  \begin{equation}\label{eq:integrated-weight}
    \left\lvert \frac{s_p([r, \infty))}{p^2} - \frac{W(1/r)}{2} \right\rvert \le B.
  \end{equation}
  \item Whenever \((K - \chi_j(\ii\nu))/\nu \to \sigma\) and \(p(r) \in (0, r]\) eventually as \(r \downarrow 0\) (including \(p(r) = r\)),
  \begin{equation}\label{eq:integrated-weight-limit}
    \lim_{r\downarrow 0} \frac{s_{p(r)}([r, \infty))}{p(r)^2 \log(1/r)} = \frac{\sigma}{\pi}.
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
For each \(p \in (0, r]\), introduce the finite optical measure \(\dd\mu_p(E) = (\pi E/p^2)\,\dd S_p(E)\), which satisfies \(F_{\mu_p, 0}(\nu) = Y_\nu(p)\). Comparing the indicator \(E^{-1}\ind{[r,\infty)}(E)\) against \(R_r(E) = \frac{2}{\pi E}\arctan(E/r)\) pointwise gives \(\abs{E^{-1}\ind{[r,\infty)} - R_r(E)} \le 2 K_r(E)\), so \(\abs{s_p([r,\infty))/p^2 - T_{\mu_p}(r)/\pi} \le Y_r(p)/r \le 2M\). Meanwhile, integrating \(\abs{Y_\nu(p) - F_\nu(0)}/\nu^2\) over \(\nu \in (r, \infty)\) using~\eqref{eq:intro-nolog} on \((r, \delta)\) (where \(L p^2/\nu^3 \le L r/\nu^2\)) and the uniform \(O(1)\) bound on \([\delta, \infty)\) bounds \(\abs{T_{\mu_p}(r) - T_\lambda(r)} \le (L + B_2/\delta)\pi\), and~\eqref{eq:pulse-cutoff} links \(T_\lambda(r)/\pi\) to \(W(1/r)/2\) up to \(F_r(0)/r \le M\), yielding~\eqref{eq:integrated-weight}. Dividing by \(\log(1/r)\) and applying Theorem~\ref{thm:pulse}(4) gives~\eqref{eq:integrated-weight-limit}.
\end{proof}

\section{Density-Only Imaginary-Time Transport Criteria}\label{sec:density}

In this section we turn the logarithm-free locality bound of Lemma~\ref{lem:weighted-barrier} into bidirectional transport criteria driven solely by the inelastic imaginary-time density correlator \(C(p, t) = \int \ee^{-tE}\,\dd S_p(E)\) along any long-wave momentum path \(p(t)\) (eventually positive with \(t\,p(t) \to 0\) as \(t \to \infty\); no continuity or monotonicity of \(p\) is assumed).

\subsection{Reverse frequency propagation and general positive filters}\label{subsec:reverse}

For \(0 < p \le 1\), write again \(\dd\mu_p(E) = (\pi E/p^2)\,\dd S_p(E)\), so \(F_{\mu_p, 0}(\nu) = Y_\nu(p)\). Given any continuous test function \(g : \R \to \R\) with \((1 + u^2) g(u)\) bounded at infinity, define the moving energy-weighted density test
\begin{equation}\label{eq:density-test}
  I_g(t) = \frac{\pi t}{p(t)^2} \int E\,g(t E)\,\dd S_{p(t)}(E) = t \int g(t E)\,\dd\mu_{p(t)}(E).
\end{equation}

\begin{lemma}[Downward frequency induction from a moving anchor]\label{lem:reverse}
Let \((s, j, K)\) be a square-torus thermodynamic limit, with fixed disk radius \(d \in (0, 1]\) and uniform bound \(Y_\nu(p) \le B\) on \([0, d]\) from Section~\ref{subsec:taper}. Suppose there exist \(C > 0\) and a path \(P(\nu) \ge 0\) with \(P(\nu)/\nu \to 0\) as \(\nu \downarrow 0\) such that eventually
\begin{equation}\label{eq:anchor}
  Y_\nu(P(\nu)) \le C\nu + \frac{2}{64^2}\,Y_{64\nu}(P(\nu)).
\end{equation}
Then there exist constants \(M, L > 0\) such that eventually as \(\nu \downarrow 0\), \(0 \le Y_\nu(p) \le M(\nu + p)\) and \(\abs{Y_\nu(p) - Y_\nu(0)} \le L p^2/\nu\) for all \(p \in [0, d]\).
\end{lemma}

\begin{proof}
Fix \(a = \min(1, (16 C_d)^{-1})\) with \(C_d\) from~\eqref{eq:telescoped}, choose \(\delta \in (0, d]\) so that~\eqref{eq:anchor}, \(P(\nu) \le a\nu\), and~\eqref{eq:short-approx} hold on \((0, \delta)\), and set \(T = \max(B, 8C, 64B/\delta)\). We prove by induction on \(n \ge 0\) that \(Y_\nu(p) \le T\nu\) for all \(p \in [0, a\nu]\) whenever \(\nu \in (0, \delta)\) satisfies \(2^n\nu \ge \delta\).

The base case \(n = 0\) is vacuous. For \(n + 1\), if \(64\nu \ge \delta\) then \(Y_\nu(p) \le B \le (64B/\delta)\nu \le T\nu\). Otherwise \(64\nu < \delta\), and the induction hypothesis gives \(Y_v(p) \le T v\) on \(0 \le p \le a v\) for every \(v \in [2\nu, \delta)\). By monotonicity of \(Y_v(p)\) in \(v\), taking \(v = \max(2\nu, p/a)\) spreads the linear bound to all of \([0, d]\): if \(v < \delta\) then \(Y_\nu(p) \le Y_v(p) \le T v\), whereas if \(v \ge \delta\) then \(Y_\nu(p) \le B \le (B/\delta)v \le T v\), so in either case
\[
  Y_\nu(p) \le T v \le \frac{2 T}{a}(\nu + p),
  \qquad p \in [0, d].
\]
Applying Lemma~\ref{lem:weighted-barrier} with \(M = 2T/a \ge B\) yields, for every \(p \in [0, a\nu]\),
\[
  \abs{Y_\nu(p) - Y_\nu(0)} \le C_d\,\frac{2T}{a}\,\frac{(a\nu)^2}{\nu}
  = (16 C_d a)\,\frac{T\nu}{8} \le \frac{T\nu}{8}.
\]
Evaluating at \(p = P(\nu)\) and using~\eqref{eq:anchor} together with \(Y_{64\nu}(P(\nu)) \le T(64\nu)\) gives \(Y_\nu(0) \le C\nu + (2/64)T\nu + T\nu/8 \le (1/8 + 1/32 + 1/8)T\nu\), whence \(Y_\nu(p) \le Y_\nu(0) + T\nu/8 \le T\nu\) for all \(p \in [0, a\nu]\), closing the induction. Because \(2^n\nu \ge \delta\) holds for some \(n\) at every \(\nu \in (0, \delta)\), we have \(Y_\nu(p) \le T\nu\) on \([0, a\nu]\) for all \(\nu \in (0, \delta)\); reapplying the monotonicity spread with \(v = \max(2\nu, p/a)\) and Lemma~\ref{lem:weighted-barrier} yields both \(Y_\nu(p) \le (2T/a)(\nu + p)\) and \(\abs{Y_\nu(p) - Y_\nu(0)} \le (2 C_d T/a) p^2/\nu\) on all of \((0, \delta) \times [0, d]\).
\end{proof}

\begin{theorem}[General positive filter equivalence and moving weak limits]\label{thm:filters}
Let \((s, j, K)\) be a square-torus thermodynamic limit and let \(p\) be a long-wave momentum path.
\begin{enumerate}
  \item \emph{Positive filters:} For any continuous function \(g : \R \to \R\) satisfying \(g(x) > 0\) for all \(x \ge 0\) and \(\lim_{u\to\infty}(1 + u^2)g(u) = 0\), \(I_g(t)\) admits eventual uniform positive lower and finite upper bounds as \(t \to \infty\) if and only if \((K - \chi_j(\ii\nu))/\nu \asymp 1\) as \(\nu \downarrow 0\).
  \item \emph{Moving weak convergence:} If \((K - \chi_j(\ii\nu))/\nu \to \sigma\), then for every continuous function \(g : \R \to \R\) such that \(\lim_{u\to\infty}(1 + u^2)g(u)\) exists and is finite,
  \begin{equation}\label{eq:moving-weak}
    \lim_{t\to\infty} I_g(t) = \sigma \int_0^\infty g(x)\,\dd x.
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
For any positive continuous \(g\) with \((1 + u^2)g(u) \to 0\) and any \(c > 0\), compactness of \([0, c]\) and the kernel comparison \(K_r(E) \le (2/c) K_{cr}(E)\) on \(E \ge cr\) yield positive constants \(B_g, C_{g,c}\) such that for every admissible measure \(\mu\) and every \(r > 0\),
\begin{equation}\label{eq:filter-sandwich}
  \frac{1}{r}\int g(E/r)\,\dd\mu \le B_g\,\frac{F_{\mu,0}(r)}{r},
  \qquad
  \frac{F_{\mu,0}(r)}{r} \le C_{g,c}\,\frac{1}{r}\int g(E/r)\,\dd\mu + \frac{2}{c}\,\frac{F_{\mu,0}(cr)}{cr}.
\end{equation}
Setting \(\mu = \mu_{p(1/\nu)}\), \(r = \nu\), and \(c = 64\), an eventual upper bound \(I_g(t) \le M_0\) implies~\eqref{eq:anchor} with \(P(\nu) = p(1/\nu)\), so Lemma~\ref{lem:reverse} propagates the upper bound back to the optical axis \(p = 0\). Once~\eqref{eq:intro-nolog} holds, \(Y_{c\nu}(P(\nu))/\nu - Y_{c\nu}(0)/\nu = O(P(\nu)^2/\nu^2) \to 0\) for every fixed \(c > 0\). Hence the first inequality in~\eqref{eq:filter-sandwich} immediately transfers upper bounds from \(Y_\nu(0)/\nu\) to \(I_g\) and lower bounds from \(I_g\) to \(Y_\nu(0)/\nu\). Conversely, given an optical lower bound \(Y_\nu(0)/\nu \ge a_0 > 0\) and an optical upper bound \(Y_\nu(0)/\nu \le M_1\), setting \(M = M_1 + 1\) ensures that for every fixed \(c > 0\), \(Y_{c\nu}(P(\nu))/(c\nu) \le M\) holds eventually as \(\nu \downarrow 0\) (since \(Y_{c\nu}(P(\nu))/(c\nu) - Y_{c\nu}(0)/(c\nu) \to 0\)); choosing \(c = 8M/a_0\) in the second inequality of~\eqref{eq:filter-sandwich} then makes the tail term \((2/c) Y_{c\nu}(P(\nu))/(c\nu) \le a_0/4\), while \(Y_\nu(P(\nu))/\nu \ge a_0/2\) eventually, giving \(C_{g,c} I_g(1/\nu) \ge a_0/4 > 0\) eventually.

For~(2), under an optical upper bound, push the weighted measures \(t\,\dd\mu_{p(t)}/(1 + (tE)^2)\) and \(t\,\dd\lambda/(1 + (tE)^2)\) forward onto \([0,1]\) via \(z = (1 + (tE)^2)^{-1}\). Because \(Y_{c/t}(p(t)) - Y_{c/t}(0) = o(1/t)\) for every \(c > 0\), the same divided-difference induction on \((1 + c z)^{-1}\) as in Theorem~\ref{thm:scaling} shows that the difference of the two functionals vanishes on every continuous function on \([0,1]\), proving~\eqref{eq:moving-weak} and simultaneously showing that \(A_a(t) - B_a(t) \to 0\) under an infrared upper bound alone, where \(B_a(t) = \frac{\pi[W(at) - W(t)]}{2\log a}\).
\end{proof}

\subsection{Incommensurable time dilations and discrete observation schedules}\label{subsec:dilations}

We now derive exact convergence criteria from two-time differences, time derivatives, and discrete observation schedules. At the purely optical level, let \(L(t) = \int \ee^{-tE}\,\dd\lambda(E)\) and \(H(t) = \int E^{-1}(1 - \ee^{-tE})\,\dd\lambda(E) = \frac{\pi}{2} W(t)\) (at \(D = 0\)). In the spirit of de Haan's two-dilation and monotone-density theorems~\cite[Theorems~3.2.5 and~3.6.8]{BGT1987}, we prove the optical Laplace and incommensurable-dilation criteria directly before transferring them to moving density correlators.

\begin{theorem}[Optical Laplace and two-dilation criteria]\label{thm:optical-dilations}
Let \(\lambda\) be admissible and set \(D = 0\).
\begin{enumerate}
  \item \emph{Elementary Laplace Tauberian equivalence:} For every \(\sigma \in \R\),
  \begin{equation}\label{eq:opt-laplace}
    \lim_{r\downarrow 0} \frac{F_r(0)}{r} = \sigma
    \;\Longleftrightarrow\;
    \lim_{t\to\infty} t \int \ee^{-tE}\,\dd\lambda(E) = \sigma.
  \end{equation}
  \item \emph{Incommensurable two-dilation criterion:} Let \(a, b > 1\) satisfy \(\log a / \log b \notin \mathbb{Q}\), and let \(\sigma, \tau \in \R\). Then
  \begin{equation}\label{eq:opt-dilations}
    \Bigl(\lim_{t\to\infty} B_a(t) = \sigma \text{ and } \lim_{t\to\infty} B_b(t) = \tau\Bigr)
    \;\Longleftrightarrow\;
    \Bigl(\sigma = \tau \text{ and } \lim_{r\downarrow 0} \frac{F_r(0)}{r} = \sigma\Bigr).
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
For~(1), the forward implication follows from the decaying-test optical weak limit in Theorem~\ref{thm:scaling} applied to \(g(x) = \ee^{-x}\) (since \((1 + x^2)\ee^{-x} \to 0\)). Conversely, if \(t L(t) \to \sigma\), push the bounded measure \(t\ee^{-tE}\,\dd\lambda(E)\) onto \([0,1]\) via \(y = \ee^{-tE}\): its \(n\)-th moment is \(t L((n+1)t) \to \sigma/(n+1) = \sigma\int_0^1 y^n\,\dd y\) for every \(n \ge 0\). Polynomial approximation on \([0,1]\) extends this to \(y \mapsto g(-\log y)/y \in C([0,1])\) (extended by zero at \(y = 0\)) for every \(g \in C_c(\R)\), recovering~\eqref{eq:weak-scaling} and hence \(F_r(0)/r \to \sigma\).

For~(2), since \(H'(t) = L(t)\) is nonnegative and nonincreasing on \((0,\infty)\), the mean-value theorem gives for every \(d > 0\) (\(a = \ee^d > 1\)),
\begin{equation}\label{eq:chord-sandwich}
  \frac{H(\ee^d t) - H(t)}{\ee^d - 1} \le t L(t) \le \frac{H(t) - H(\ee^{-d} t)}{1 - \ee^{-d}}
  = \ee^d\,\frac{H(\ee^d s) - H(s)}{\ee^d - 1}\bigg|_{s = \ee^{-d} t}.
\end{equation}
The set \(\mathcal{G} = \{d \in \R : \lim_{t\to\infty} [H(\ee^d t) - H(t)] \text{ exists}\}\) is an additive subgroup of \(\R\) containing \(\log a\) and \(\log b\); for \(d \in \mathcal{G} \cap (0, \infty)\), write \(L_d = \lim_{t\to\infty}[H(\ee^d t) - H(t)]/(\ee^d - 1)\). Fixing \(d_0 = \log a \in \mathcal{G}\) in the right-hand bound of~\eqref{eq:chord-sandwich} provides a uniform bound \(0 \le t L(t) \le B\) eventually, whence the left-hand bound forces \(0 \le L_d \le B\) for every positive \(d \in \mathcal{G}\). Because \(\log a / \log b \notin \mathbb{Q}\), \(\mathcal{G}\) is dense in \(\R\). Choosing arbitrarily small positive \(d \in \mathcal{G}\) in~\eqref{eq:chord-sandwich} confines \(t L(t)\) to intervals of width \((\ee^d - 1)L_d + o(1) \le (\ee^d - 1)B + o(1) \to 0\), proving that \(t L(t)\) is Cauchy as \(t \to \infty\). Its limit \(\sigma_0\) equals \(\lim F_r(0)/r\) by~(1) and forces both \(B_a(t) \to \sigma_0\) and \(B_b(t) \to \sigma_0\), so \(\sigma = \tau = \sigma_0\).
\end{proof}

Combining Lemma~\ref{lem:reverse}, Theorem~\ref{thm:filters}, and Theorem~\ref{thm:optical-dilations} yields both continuous and discrete density-only transport criteria. Define the energy-weighted decay rate
\begin{equation}\label{eq:density-rate}
  R(t) = \frac{\pi t}{p(t)^2} \int E\ee^{-tE}\,\dd S_{p(t)}(E).
\end{equation}

\begin{theorem}[Continuous and discrete density-only criteria]\label{thm:all-density}
Let \((s, j, K)\) be a square-torus thermodynamic limit.
\begin{enumerate}
  \item \emph{Fixed-momentum differences:} For any long-wave path \(p\) and any single \(a > 1\), \(A_a(t)\) admits eventual two-sided positive bounds as \(t \to \infty\) if and only if \((K - \chi_j(\ii\nu))/\nu \asymp 1\) as \(\nu \downarrow 0\), while under an infrared upper bound alone \(A_a(t) - B_a(t) \to 0\), and \((K - \chi_j(\ii\nu))/\nu \to \sigma\) implies \(A_a(t) \to \sigma\). For any \(a, b > 1\) with \(\log a/\log b \notin \mathbb{Q}\) and any two (possibly distinct) long-wave paths \(p, q\), convergence \(A_a^{(p)}(t) \to \sigma\) and \(A_b^{(q)}(t) \to \tau\) forces \(\sigma = \tau\) and \((K - \chi_j(\ii\nu))/\nu \to \sigma\); in particular~\eqref{eq:intro-23} holds (using \(\log 2/\log 3 \notin \mathbb{Q}\)).
  \item \emph{Single-time decay rate:} Along any long-wave path \(p\), differentiating in time with momentum held fixed gives eventually
  \[
    R(t) = -\frac{\pi t}{p(t)^2}\,\partial_t C(p, t)\big|_{p=p(t)}.
  \]
  Moreover, eventual two-sided positive bounds on \(R(t)\) are equivalent to \((K - \chi_j(\ii\nu))/\nu \asymp 1\) as \(\nu \downarrow 0\), and \(R(t) \to \sigma\) if and only if \((K - \chi_j(\ii\nu))/\nu \to \sigma\).
  \item \emph{Uniform-mesh adjacent differences:} For any fixed spacing \(\Delta > 0\) and sequence \(p_n\) with \(p_n > 0\) eventually and \(n p_n \to 0\), the single discrete sequence \(D_n\) in~\eqref{eq:intro-Dn} admits eventual two-sided positive bounds if and only if \((K - \chi_j(\ii\nu))/\nu \asymp 1\) as \(\nu \downarrow 0\), and \(D_n \to \sigma\) if and only if \((K - \chi_j(\ii\nu))/\nu \to \sigma\).
  \item \emph{General observation grids:} Let \(T : \Nat \to \R\) be strictly increasing with \(T_n \to \infty\) and \(T_{n+1}/T_n \to 1\), let \(p_n > 0\) eventually with \(p_n T_n \to 0\), and set \(\widetilde{A}_b(n) = \pi[C(p_n, T_n) - C(p_n, b T_n)]/(p_n^2 \log b)\). Then for any fixed \(a > 1\), eventual two-sided positive bounds on \(\widetilde{A}_a(n)\) are equivalent to \((K - \chi_j(\ii\nu))/\nu \asymp 1\) as \(\nu \downarrow 0\), and for any \(b > 1\) with \(\log a/\log b \notin \mathbb{Q}\), simultaneous convergence \(\widetilde{A}_a(n) \to \sigma\) and \(\widetilde{A}_b(n) \to \tau\) is equivalent to \(\sigma = \tau\) and \((K - \chi_j(\ii\nu))/\nu \to \sigma\) (specializing at \(T_n = n\Delta\) to samples at \(n\Delta, 2n\Delta, 3n\Delta\)).
\end{enumerate}
\end{theorem}

\begin{proof}[Proof outline]
Part~(1) instantiates Theorem~\ref{thm:filters} with the positive filter \(g_a(x) = (\ee^{-x} - \ee^{-ax})/(x\log a)\) (extended continuously by \((a-1)/\log a\) at \(x = 0\)) to get \(I_{g_a}(t) = A_a(t)\), and pairs \(A_a(t) - B_a(t) \to 0\) with Theorem~\ref{thm:optical-dilations}(2). Part~(2) differentiates \(C(p, t)\) under the integral sign (justified by finite first moment \(m_1(S_p) < \infty\)) and instantiates Theorem~\ref{thm:filters} with \(g(x) = \ee^{-x}\) plus Theorem~\ref{thm:optical-dilations}(1).

For~(3), set \(n(t) = \lfloor t/\Delta\rfloor\), so \(n(t)\Delta \le t < (n(t)+1)\Delta\) and \(\tilde{p}(t) = p_{n(t)}\) is a long-wave path. By the mean-value theorem on \([n\Delta, (n+1)\Delta]\), \(D_n = n\Delta\, L_{p_n}(x_n)\) for some \(x_n \in (n\Delta, (n+1)\Delta)\), where \(L_p(s) = \int \ee^{-sE}\,\dd\mu_p\). Elementary exponential bounds give for all sufficiently large \(t\) (once \(t > 2\Delta\) and \(p_{n(t)} \in (0, 1]\)),
\[
  t L_{p_{n(t)}}(2t) \le 2 D_{n(t)},
  \qquad
  \abs{D_{n(t)} - t L_{p_{n(t)}}(t)} \le 5\Delta\, L_{p_{n(t)}}(t/4).
\]
The first inequality propagates an upper bound on \(D_n\) back to the optical axis via the filter \(g(x) = \ee^{-2x}\); once the infrared upper bound holds, \(t L_{\tilde{p}(t)}(t/4) = O(1)\), so the second inequality gives \(D_{n(t)} - R^{(\tilde{p})}(t) = O(\Delta/t) \to 0\), reducing~(3) to~(2).

For~(4), let \(i(t)\) select the largest grid index with \(x(t) = T_{i(t)} \le t\); then \(T_{n+1}/T_n \to 1\) forces \(x(t)/t \to 1\) and \(\tilde{p}(t) = p_{i(t)}\) is a long-wave path. Comparing the two chords of \(H_p\) at \(x(t)\) and \(t\) yields
\[
  t L_{\tilde{p}(t)}(at) \le 2 \widetilde{A}_a(i(t)),
  \qquad
  \abs{\widetilde{A}_a(i(t)) - A_a^{(\tilde{p})}(t)} \le \frac{a+1}{\log a}\left(1 - \frac{x(t)}{t}\right) t L_{\tilde{p}(t)}(t/2),
\]
which propagates upper bounds via \(g(x) = \ee^{-ax}\) and shows \(\widetilde{A}_a(i(t)) - A_a^{(\tilde{p})}(t) \to 0\), reducing~(4) to~(1).
\end{proof}

\subsection{Moving energy-window laws}\label{subsec:windows}

When the Matsubara slope converges, Theorem~\ref{thm:filters}(2) extends from continuous functions to indicator cutoffs even if the moving density measures carry atoms at the window endpoints.

\begin{theorem}[Moving energy bands and inverse moments]\label{thm:windows}
Let \((s, j, K)\) be a square-torus thermodynamic limit, let \(p\) be a long-wave momentum path, and suppose \((K - \chi_j(\ii\nu))/\nu \to \sigma\). Then for every \(0 < u < v\),
\begin{equation}\label{eq:windows-both}
  \lim_{t\to\infty} \frac{s_{p(t)}((u/t, v/t])}{p(t)^2} = \frac{\sigma}{\pi}\log\frac{v}{u},
  \qquad
  \lim_{t\to\infty} \frac{X_{\ge u/t}(p(t))}{t\,p(t)^2} = \frac{2\sigma}{\pi u}.
\end{equation}
\end{theorem}

\begin{proof}
Observe that \(s_{p(t)}((u/t, v/t])/p(t)^2 = I_{g_1}(t)\) and \((t\,p(t)^2)^{-1} X_{\ge u/t}(p(t)) = I_{g_2}(t)\), where \(g_1(x) = (\pi x)^{-1}\ind{(u, v]}(x)\) and \(g_2(x) = 2(\pi x^2)^{-1}\ind{[u, \infty)}(x)\). For any \(\varepsilon \in (0, u/2)\), sandwich \(g_1\) and \(g_2\) between continuous nonnegative ramps \(g_j^- \le g_j \le g_j^+\) on \([0, \infty)\) such that \((1 + x^2) g_j^\pm(x)\) has a finite limit as \(x \to \infty\) (zero for \(g_1^\pm\), and \(2/\pi\) for \(g_2^\pm\)) and \(\int_0^\infty (g_j^+ - g_j^-)\,\dd x \to 0\) as \(\varepsilon \downarrow 0\). Applying Theorem~\ref{thm:filters}(2) to \(g_j^\pm\) and letting \(\varepsilon \downarrow 0\) evaluates both limits in~\eqref{eq:windows-both} without excluding atoms at \(u/t\) or \(v/t\).
\end{proof}

\section{Ground-State Charge Concentration and Plateaus}\label{sec:concentration}

Alongside the transport and dynamical constraints of Sections~\ref{sec:optical}--\ref{sec:density}, two purely static ground-state mechanisms govern charge fluctuations in two-dimensional lattice models: cubic exponential concentration of box charge around isolated-subsquare equilibrium densities, and neutral plateaus induced by exact additive Hermitian constraints (ground-space plateaus when \(H = H^\dagger\)).

\subsection{Cubic exponential box-charge concentration tails}\label{subsec:concentration}

A cubic exponential scaling \(\exp(-c r^3)\) also appears in zero-temperature bounds on the emptiness formation probability of the two-dimensional spin-\(1/2\) XXZ model~\cite[Theorem~1.1]{Crawford2016}; here we establish cubic upper tails for arbitrary fixed charge-density deviations beyond the interval selected by one-sided isolated-subsquare pressure derivatives.

On a finite configuration space \(\Omega\) with Hermitian Hamiltonian \(H\), normalized zero-energy eigenstate \(\psi\) (\(H\psi = 0\), \(\norm{\psi}_2^2 = 1\)), diagonal box charge \(N : \Omega \to \R\), and box side length \(R > 0\), define the Born deviation probability outside the open interval \((l - \delta, u + \delta)\) (including its endpoints) by
\begin{equation}\label{eq:deviation}
  \mathrm{dev}(\psi, N, R; l, u, \delta)
  = \sum_{i \in \Omega} \ind{\{N_i / R^2 \le l - \delta \;\text{or}\; N_i / R^2 \ge u + \delta\}}\,\abs{\psi_i}^2.
\end{equation}

In the abstract setting, a sequence of complex matrices \(H_j = I_j + O_j + W_j\) with box charges \(N_j\) and integer side lengths \(R_j \in \Nat\) (\(R_j \to \infty\)) forms a \emph{separated-box decomposition} with limiting pressure \(P(t)\) if an interior subsquare \(I_j\) is separated from the exterior \(O_j\) via a Hermitian boundary term \(W_j\) whose row \(\ell^1\)-norm satisfies \(\sum_k \abs{(W_j)_{ik}} \le B R_j\) eventually; for every small \(t\) near \(0\), there is an interior lower bound \(e_j(t)\) satisfying \(e_j(t)/R_j^2 \to -P(t)\) and eventually (in \(j\)) \(e_j(t)\norm{x}_2^2 \le \RePart\ip{x}{I_j x} - t\ip{x}{N_j x}\) for all \(x\); and eventually in \(j\), the exterior obeys \(\RePart\ip{x}{O_j x} \ge o_j\norm{x}_2^2\), a normalized simultaneous trial vector (\(\norm{y}_2^2 = 1\)) achieves \(\RePart\ip{y}{I_j y} + \RePart\ip{y}{O_j y} \le e_j(0) + o_j\), and the total Hamiltonian permits a subarea energy excess \(\RePart\ip{x}{H_j x} \ge -G_j\norm{x}_2^2\) with \(G_j/R_j^2 \to 0\). In addition, a \emph{layer-charge decomposition} of \((H_j, N_j, R_j)\) with constant \(C > 0\) equips each configuration with layer charges \(q_{j,k}\) (\(0 \le k \le R_j\)) such that \(N_j = \sum_{k=1}^{R_j} q_{j,k}\); for every \(1 \le k \le R_j\), \(\abs{q_{j,k}} \le C R_j\) and \(\sum_{l:\, q_{j,k}(l)\ne q_{j,k}(i)}\abs{(H_j)_{il}} \le C R_j\); and for every pair \((i, l)\) with \((H_j)_{il} \ne 0\), total layer-charge conservation \(\sum_{k=0}^{R_j}(q_{j,k}(i) - q_{j,k}(l)) = 0\) holds and there exists \(y_{il} \in \R\) with \(\sum_{k=0}^{R_j}\abs{k - y_{il}}\abs{q_{j,k}(i) - q_{j,k}(l)} \le C\).

On concrete square-torus tensor products with finite-range charge-conserving local interactions \((T_j, n_j, u_j, R, J)\) of side \(L_j + 1 \ge r_j\) (Definition~\ref{def:square}), define the \(r_j \times r_j\) subsquare \(\Lambda_{r_j}^{\mathrm{in}} = \{z \in \Lambda_{L_j} : z_1 < r_j,\, z_2 < r_j\}\), its diagonal charge \(N_{\mathrm{in}, j}(i) = \sum_{z \in \Lambda_{r_j}^{\mathrm{in}}} n_j(z, i_z)\), and the isolated subsquare Hamiltonian \(H_{\mathrm{open}, j} = \sum_{a :\, \forall b,\, a + u_{j,b} \in \Lambda_{r_j}^{\mathrm{in}}} T_{j,a}\), retaining only terms supported entirely inside the subsquare.

\begin{theorem}[Cubic exponential box-charge concentration]\label{thm:concentration}
\begin{enumerate}
  \item \emph{Abstract separated-box concentration:} Assume a separated-box decomposition \((H_j, N_j, R_j, P)\) with \(R_j \in \Nat\) and \(R_j \to \infty\), one-sided pressure derivatives
  \[
    l = \lim_{h\downarrow 0} \frac{P(0) - P(-h)}{h},
    \qquad
    u = \lim_{h\downarrow 0} \frac{P(h) - P(0)}{h},
  \]
  and eventually \(H_j = H_j^\dagger\), \(H_j \psi_j = 0\), \(\norm{\psi_j}_2^2 = 1\), and a layer-charge decomposition with constant \(C > 0\). Then for every \(\delta > 0\) there exists \(c > 0\) such that eventually
  \begin{equation}\label{eq:cubic-tail}
    \mathrm{dev}(\psi_j, N_j, R_j; l, u, \delta) \le 2\,\ee^{-c R_j^3}.
  \end{equation}
  In particular, if \(P\) is differentiable at \(0\) with \(P'(0) = n\), then~\eqref{eq:cubic-tail} holds with \(l = u = n\).
  \item \emph{Square-torus tensor-product specialization:} Let \(N, R \in \Nat\), \(d \ge 1\), \(J, \delta > 0\), and \(r_j \to \infty\). Assume that eventually \(r_j \le L_j + 1\), \((T_j, n_j, u_j, R, J)\) is a finite-range charge-conserving local interaction, \(H_j = \sum_a T_{j,a}\) satisfies \(H_j \psi_j = 0\), \(\norm{\psi_j}_2^2 = 1\), and \(\ip{x}{H_j x} \ge -G_j \norm{x}_2^2\) with \(G_j / r_j^2 \to 0\), and for small \(t\) near \(0\) the isolated-subsquare biased ground energy obeys
  \begin{equation}\label{eq:isolated-pressure}
    \lim_{j\to\infty} \frac{\lambda_{\min}\bigl(H_{\mathrm{open}, j} - t N_{\mathrm{in}, j}\bigr)}{r_j^2} = -P(t),
  \end{equation}
  with one-sided derivatives \(l = P'_-(0)\) and \(u = P'_+(0)\). Then there exists \(c > 0\) such that eventually \(\mathrm{dev}(\psi_j, N_{\mathrm{in}, j}, r_j; l, u, \delta) \le 2\,\ee^{-c r_j^3}\).
\end{enumerate}
\end{theorem}

\begin{proof}
We outline the one-sided lower tail \(N_i / R^2 \le l - \delta\); replacing \(N\) by \(-N\) gives the upper tail \(N_i / R^2 \ge u + \delta\), and summing yields~\eqref{eq:cubic-tail}.

First, fix \(\varepsilon = \delta/8\) and construct a ramped charge \(Q(i) = \sum_{k=1}^R \min(k/t_0, 1)\, q_k(i)\) with ramp width \(t_0 = (\varepsilon/C) R\). Because the ramp is \((1/t_0)\)-Lipschitz and equals \(1\) for \(k \ge t_0\), the layer-charge hypotheses yield \(\abs{Q_i - N_i} \le (\delta/8) R^2\), \(R\abs{Q_i - Q_l} \le B_1\) whenever \(H_{il} \ne 0\), and \(\sum_{l:\, Q_l \ne Q_i}\abs{H_{il}} \le B_1 R^2\) with \(B_1 = \max(C, 8C^2/\delta)\).

Second, choose \(h > 0\) small enough that \((P(0) - P(-h))/h \ge l - \delta/8\). Combining the interior, exterior, boundary, and normalized simultaneous trial bounds of the separated-box decomposition yields, for all sufficiently large \(j\) and every vector \(x\),
\begin{equation}\label{eq:variational-floor}
  h\Bigl((l - \tfrac{\delta}{4}) R^2 \norm{x}_2^2 - \ip{x}{N x}\Bigr) \le \ip{x}{H x}.
\end{equation}

Third, choose \(b > 0\) small enough that \(\abs{1 - \ee^u} \le (h\delta/8)/B_1\) whenever \(\abs{u} \le b B_1\). Set \(t = (l - \delta/2) R^2\) and define the exponentially tilted vector \(x_i = \ee^{-b R(Q_i - t)} \psi_i\). Because \(H\psi = 0\), \(x\) satisfies the exact matrix identity
\[
  (H x)_i = \sum_l H_{il}\bigl(1 - \ee^{-b R(Q_i - Q_l)}\bigr) x_l =: (R_{bR} x)_i.
\]
For every nonzero entry \(H_{il}\) with \(Q_i \ne Q_l\), we have \(b R \abs{Q_i - Q_l} \le b B_1\), so \(\abs{(R_{bR})_{il}} \le ((h\delta/8)/B_1)\abs{H_{il}}\). By symmetry \(\abs{H_{il}} = \abs{H_{li}}\) and the Schur row-sum bound,
\[
  \ip{x}{H x} = \RePart\ip{x}{R_{bR} x} \le \frac{h\delta}{8} R^2 \norm{x}_2^2.
\]
Comparing this upper bound with~\eqref{eq:variational-floor} and using \(\abs{Q_i - N_i} \le (\delta/8) R^2\) forces \(\ip{x}{Q x} \ge t \norm{x}_2^2\). Now apply the elementary pointwise inequality \(1 + 2 b R(Q_i - t) \le \ee^{2 b R(Q_i - t)}\) multiplied by \(\abs{x_i}^2 = \ee^{-2 b R(Q_i - t)}\abs{\psi_i}^2\) and sum over \(i\):
\[
  \norm{x}_2^2 + 2 b R\bigl(\ip{x}{Q x} - t\norm{x}_2^2\bigr) \le \norm{\psi}_2^2 = 1.
\]
Because \(\ip{x}{Q x} - t\norm{x}_2^2 \ge 0\), we obtain \(\norm{x}_2^2 \le 1\) directly without differentiating a free energy. On the tail event \(N_i/R^2 \le l - \delta\), we have \(Q_i - t \le -(\delta/4) R^2\), so \(\ee^{-2 b R(Q_i - t)} \ge \ee^{(b\delta/2) R^3}\), and Markov's inequality yields \(\sum_{N_i/R^2 \le l - \delta}\abs{\psi_i}^2 \le \ee^{-(b\delta/2) R^3}\).

For~(2), on a square torus with finite-range charge-conserving local interactions, partitioning interaction anchors into interior, exterior, and \(O(r_j)\) boundary-crossing terms, constructing product trials across the tensor-product cut, and stratifying sites by taxicab depth from the subsquare boundary verify both the separated-box and layer-charge hypotheses.
\end{proof}

\subsection{Additive Hermitian constraints and neutral plateaus}\label{subsec:plateau}

Theorem~\ref{thm:concentration} constrains charge fluctuations inside a fixed zero-energy eigenstate, whereas the next proposition shows that exact Hermitian constraints summing to the centered total charge immediately open a neutral plateau for the real quadratic form (and a ground-space plateau when \(H\) is Hermitian).

\begin{proposition}[Neutral plateau from additive Hermitian penalties]\label{prop:plateau}
Let \(H, N\) be finite-dimensional complex matrices with \(\RePart\ip{x}{H x} \ge 0\) for all \(x\), \(H\psi = 0\), and \(\norm{\psi}_2^2 = 1\). Let \(\{A_j\}\) be a finite family of Hermitian matrices satisfying \(\sum_j A_j = N\) and \(A_j \psi = 0\) for every \(j\), and define the functional-calculus penalty \(P_A = \sum_j \abs{A_j}\). For every \(\varepsilon > 0\) and every real \(t\) with \(\abs{t} < \varepsilon\), the perturbed operator \(L = H + \varepsilon P_A - t N\) satisfies:
\begin{enumerate}
  \item \(\RePart\ip{\psi}{L \psi} = 0\) (and hence \(\lambda_{\min}(L) = 0\) whenever \(H = H^\dagger\));
  \item \(\RePart\ip{x}{L x} \ge \RePart\ip{x}{H x} + (\varepsilon - \abs{t})\,\abs{\ip{x}{N x}}\) for every vector \(x\);
  \item every vector \(x\) with \(\RePart\ip{x}{L x} = 0\) obeys \(N x = 0\).
\end{enumerate}
\end{proposition}

\begin{proof}
By the spectral theorem for each Hermitian matrix \(A_j\), \(\abs{\ip{x}{A_j x}} \le \ip{x}{\abs{A_j} x}\) with equality \(\ip{x}{\abs{A_j} x} = 0\) if and only if \(A_j x = 0\). Summing over \(j\) yields \(\abs{\ip{x}{N x}} \le \ip{x}{P_A x}\) (with \(\ip{x}{N x}\) and \(\ip{x}{P_A x}\) real) and \(\ip{x}{P_A x} = 0 \iff \forall j,\, A_j x = 0\). Hence \(\RePart\ip{\psi}{L\psi} = 0\), and for every \(x\),
\[
  \RePart\ip{x}{L x} \ge \RePart\ip{x}{H x} + (\varepsilon - \abs{t})\,\ip{x}{P_A x}
  \ge \RePart\ip{x}{H x} + (\varepsilon - \abs{t})\,\abs{\ip{x}{N x}}.
\]
If \(\RePart\ip{x}{L x} = 0\), nonnegativity of \(\RePart\ip{x}{H x}\) and \(\varepsilon - \abs{t} > 0\) force \(\ip{x}{P_A x} = 0\), hence \(A_j x = 0\) for all \(j\) and \(N x = \sum_j A_j x = 0\).
\end{proof}

\section{Positive Peierls Worldline Laws}\label{sec:worldlines}

We now turn to Layer~3: systems equipped with a positive worldline representation with stationary single-interval increments whose centered displacement characteristic function agrees in real part with the Peierls-twisted imaginary-time evolution. All results of Sections~\ref{sec:optical}--\ref{sec:concentration} hold without this positivity assumption; conversely, when a positive path law is present, the two-sided infrared condition~\eqref{eq:intro-BM4} enforces universal inverse-square anticorrelations between disjoint time blocks and rules out uniform \(L^2\) Markov mixing.

\subsection{Inverse-square block anticorrelations}\label{subsec:worldline-abstract}

Let \((\Omega, \rho)\) be a probability space and \(X : \Nat \to L^2(\Omega, \rho; \R)\) a process with stationary single-interval increments: \(X_{n+k} - X_k\) has the same distribution as \(X_n - X_0\) for all \(n, k \in \Nat\). Write \(\kappa_\rho(Y) = -\RePart\,\varphi_{Y - \E[Y]}''(0)\) for the negative second derivative at zero of the real part of the centered characteristic function \(\varphi_{Y - \E[Y]}(\theta) = \E[\ee^{\ii\theta(Y - \E[Y])}]\), which equals \(\Var_\rho(Y)\) for any \(Y \in L^2(\rho)\). Given a block length \(\Delta > 0\), an admissible optical measure \(\lambda\), and \(D \ge 0\), say that \((\rho, X)\) \emph{matches the pulse} at \((\lambda, D, \Delta)\) if \(\kappa_\rho(X_n - X_0) = W(n\Delta)\) for all \(n \in \Nat\), and define the lag-\(k\) block covariance \(c_k^{\mathrm{cov}} = \Cov_\rho(X_1 - X_0,\, X_{k+1} - X_k)\) and the spectral correlation sequence
\begin{equation}\label{eq:corr}
  c_0 = W(\Delta),
  \qquad
  c_k = -\frac{1}{\pi} \int_{(0,\infty)} \ee^{-(k-1)\Delta E}\bigl(1 - \ee^{-\Delta E}\bigr)^2 \frac{\dd\lambda(E)}{E}
  \quad (k \ge 1).
\end{equation}

\begin{theorem}[Block covariances and inverse-square tails]\label{thm:worldline-abstract}
Let \(\lambda\) be admissible, \(D \ge 0\), and \(\Delta > 0\).
\begin{enumerate}
  \item \emph{Variance and thermodynamic covariance:} Whenever \((\rho, X)\) has stationary single-interval increments and matches the pulse at \((\lambda, D, \Delta)\), one has \(\Var_\rho(X_{n+k} - X_k) = W(n\Delta)\) for all \(n, k \in \Nat\) and \(c_k^{\mathrm{cov}} = c_k\) for all \(k \in \Nat\). More generally, for any sequence of processes \((\rho_j, X^{(j)})\) with stationary single-interval increments and positive volumes \(V_j > 0\) satisfying \(\kappa_{\rho_j}(X_n^{(j)} - X_0^{(j)})/V_j \to W(n\Delta)\) at every fixed \(n \in \Nat\),
  \[
    \lim_{j\to\infty} \frac{\Var_{\rho_j}(X_{n+k}^{(j)} - X_k^{(j)})}{V_j} = W(n\Delta),
    \qquad
    \lim_{j\to\infty} \frac{\Cov_{\rho_j}(X_1^{(j)} - X_0^{(j)},\, X_{k+1}^{(j)} - X_k^{(j)})}{V_j} = c_k.
  \]
  \item \emph{Anticorrelation and first-moment obstruction:} For every \(k \ge 1\), \(c_k \le 0\), and for every \(n \in \Nat\),
  \begin{equation}\label{eq:var-sum}
    W(n\Delta) = n c_0 + 2 \sum_{i=0}^{n-1} (n - i - 1)\, c_{i+1},
    \qquad
    c_0 + 2 \sum_{k=1}^\infty c_k = D\Delta.
  \end{equation}
  Consequently, if \(c_k \ge 0\) for all \(k \ge 1\), then \(W(n\Delta) = n c_0 = n D\Delta\) is purely linear; if \(\sum_{k=1}^\infty k\abs{c_k} < \infty\), then \(\abs{W(n\Delta) - n D\Delta} \le 2 \sum_{k=1}^\infty k\abs{c_k}\) uniformly for all \(n \in \Nat\), so at \(D = 0\) any unbounded \(W\) already forces \(\sum_{k=1}^\infty k\abs{c_k} = \infty\).
  \item \emph{Inverse-square tails and asymptotic slope limit:} Under condition~\eqref{eq:intro-BM4} (at \(D = 0\)), the sequence \((-c_k)_{k\ge 1}\) is nonincreasing, there exist constants \(c, C > 0\) such that \(c k^{-2} \le -c_k \le C k^{-2}\) for \emph{all} \(k \ge 1\), and \(\sum_{k=1}^\infty k\abs{c_k} = \infty\) (while \(\sum_{k=1}^\infty \abs{c_k} < \infty\)). Independently of~\eqref{eq:intro-BM4}, at \(D = 0\), if \(F_r(0)/r \to \sigma\) (including \(\sigma = 0\)),
  \begin{equation}\label{eq:inv-sq-limit}
    \lim_{k\to\infty} k^2 c_k = -\frac{\sigma}{\pi}.
  \end{equation}
  \item \emph{Abstract realization:} For every admissible \(\lambda\), \(D \ge 0\), and \(\Delta > 0\), there exists a probability space \((\Omega, \rho)\) and a real process \(X\) with stationary single-interval increments matching \(W(n\Delta)\), with measure-preserving time-shift maps \(T_k\) satisfying \(X_{n+k} - X_k = (X_n - X_0) \circ T_k\).
\end{enumerate}
\end{theorem}

\begin{proof}[Proof outline]
For~(1) and~(2), polarization expresses \(2 c_k = W((k+1)\Delta) - 2 W(k\Delta) + W((k-1)\Delta)\) for \(k \ge 1\), canceling the linear term \(D\tau\) in~\eqref{eq:intro-W} and giving~\eqref{eq:corr} via \(2\ee^{-k\Delta E} - \ee^{-(k+1)\Delta E} - \ee^{-(k-1)\Delta E} = -\ee^{-(k-1)\Delta E}(1 - \ee^{-\Delta E})^2 \le 0\). Summing the telescoping second differences gives the first identity in~\eqref{eq:var-sum} and \(c_0 + 2\sum_{k=1}^{n} c_k = W((n+1)\Delta) - W(n\Delta) = D\Delta + \frac{2}{\pi}\int \ee^{-n\Delta E}(1 - \ee^{-\Delta E})E^{-1}\,\dd\lambda(E) \to D\Delta\) by dominated convergence with integrable majorant \((1 - \ee^{-\Delta E})/E\), establishing the infinite sum rule. Writing \(W(n\Delta) - n D\Delta = -2\sum_{k=1}^{n-1} k c_k - 2 n \sum_{k=n}^\infty c_k\) bounds \(\abs{W(n\Delta) - n D\Delta} \le 2\sum_{k\ge 1} k\abs{c_k}\).

For~(3), monotonicity of \(-c_k\) is immediate from \(\ee^{-(k-1)\Delta E}\). Bounding \((1 - \ee^{-\Delta E})^2/E\) against \(\Delta^2 E\) at low energy and comparing with wide relative bands~\eqref{eq:wide-bands} at scale \(E \asymp (k\Delta)^{-1}\) yields \(c k^{-2} \le -c_k \le C k^{-2}\) for large \(k\); strict positivity of \(-c_k\) for every \(k \ge 1\) under~\eqref{eq:intro-BM4} upgrades this to all \(k \ge 1\) and forces \(\sum k\abs{c_k} = \infty\). Under \(F_r(0)/r \to \sigma\), sandwiching the positive kernel in~\eqref{eq:corr} by
\[
  \Delta^2 E \ee^{-(k+1)\Delta E}
  \le \frac{\ee^{-(k-1)\Delta E}(1 - \ee^{-\Delta E})^2}{E}
  \le \Delta^2 E \ee^{-(k-1)\Delta E}
\]
and applying the decaying-test optical weak limit of Theorem~\ref{thm:scaling} to \(g(u) = u\ee^{-u}\) (obeying \((1 + u^2)g(u) \to 0\)) at scales \(r = ((k \pm 1)\Delta)^{-1}\) evaluates \(k^2 c_k \to -(\sigma/\pi)\int_0^\infty u\ee^{-u}\,\dd u = -\sigma/\pi\).

For~(4), set \(\Omega = \R \times (\R / 2\pi\Z)\) with product law of a positive frequency measure and uniform Haar phase, and define \(X_n(\nu, \theta) = a(\nu)\bigl[\cos(\theta + n\Delta\nu) - \cos\theta\bigr]\) with amplitude chosen so \(\E_\theta[X_n(\nu, \theta)^2] = a(\nu)^2(1 - \cos(n\Delta\nu))\) integrates to \(W(n\Delta)\); phase rotation \((\nu, \theta) \mapsto (\nu, \theta + k\Delta\nu)\) provides the measure-preserving shifts.
\end{proof}

\subsection{Microscopic Peierls paths and Markov mixing exclusion}\label{subsec:worldline-micro}

In contrast to ground-state Green's function Monte Carlo estimators that extract superfluid stiffness from the asymptotic growth of mean-square worldline displacement~\cite{Zhang1995} or the complete thermal-circle winding identity~\cite{Pollock1987} (treated separately in Proposition~\ref{prop:full-circle}(2)), we here take the thermodynamic limit at fixed interval length and retain the full time dependence of the variance.

To connect microscopic lattice Hamiltonians to Theorem~\ref{thm:worldline-abstract}, consider first a finite-volume channel decomposition \(H = \sum_e B_e\) with volume \(V > 0\) admitting a ground eigenbasis \((U, E, \psi)\), real longitudinal displacements \(d_e\), Peierls-twisted operator \(H(\theta) = \sum_e \ee^{\ii d_e \theta} B_e\) (not required to be Hermitian away from \(\theta = 0\)), Hermitian current \(J = \sum_e (\ii d_e) B_e\), and normalized contact \(K_{\mathrm{box}} = -V^{-1}\sum_e d_e^2\RePart\ip{\psi}{B_e\psi}\). We call these data a \emph{finite-volume Peierls path law} at spacing \(\Delta > 0\) when the real part of the centered characteristic function agrees with the twisted imaginary-time evolution for every \(n \in \Nat\) and all sufficiently small \(\theta\) near \(0\):
\begin{equation}\label{eq:pathbox}
  \E_\rho\Bigl[\cos\bigl(\theta (X_n - X_0 - \E_\rho[X_n - X_0])\bigr)\Bigr]
  = \RePart\,\ip{\psi}{\ee^{-n\Delta H(\theta)}\psi},
\end{equation}
while probability-measure normalization and stationary single-interval increments of \((\rho, X)\) enter as separate hypotheses in Theorem~\ref{thm:peierls-paths}. On square-torus tensor products with finite-range charge-conserving local interactions \((T, n, u, R, B)\), each transition matrix element \((i, j)\) of anchor \(a\) carries longitudinal charge displacement \(d_{a,i,j} = \sum_b x(u_b)[n_{a+u_b}(i_{a+u_b}) - n_{a+u_b}(j_{a+u_b})]\), defining the Peierls-twisted Hamiltonian \((H_{\mathrm{field}}(\theta))_{ij} = \sum_a \ee^{\ii d_{a,i,j}\theta} (T_a)_{ij}\); pairing a finite-volume square-torus model with a path law having stationary single-interval increments and obeying~\eqref{eq:pathbox} for \(H_{\mathrm{field}}(\theta)\) defines a \emph{Peierls-resolved square-torus model}.

\begin{theorem}[Microscopic Peierls path limits]\label{thm:peierls-paths}
The thermodynamic limits of finite-volume Peierls path laws satisfy:
\begin{enumerate}
  \item \emph{Abstract Peierls path limit:} Let \((\rho_n, X^{(n)})\) be a sequence of finite-volume Peierls path laws on probability spaces with stationary single-interval increments at fixed \(\Delta > 0\) whose contacts \(k_n \to K\) and full current spectral functionals \(L_n(f) = V_n^{-1}\sum_i \abs{(U_n^\dagger J_n\psi_n)_i}^2 f(E_{n,i})\) (including zero-energy elastic terms) converge weakly against bounded continuous functions to a finite measure \(j\) on \([0, \infty)\). Then \(j(\{0\}) = 0\), \(E^{-1} \in L^1(j)\), \(\dd\lambda = (\pi/E)\,\dd j\) is admissible, \(D := K - 2\int E^{-1}\,\dd j \ge 0\), \(K - \chi_j(\ii\nu) = F_{\lambda, D}(\nu)\) for all \(\nu > 0\), and the normalized variances and block covariances converge to \(W(m\Delta)\) and \(c_k\).
  \item \emph{Square-torus specialization:} The square-torus specialization is Theorem~\ref{thm:worldline-main}.
\end{enumerate}
\end{theorem}

\begin{proof}[Proof outline]
Expanding \(\ee^{-\tau H(\theta)}\) to second order in \(\theta\) at \(\theta = 0\) via Duhamel's formula and equating the symmetric second-difference quotient of~\eqref{eq:pathbox} at \(\theta = 0\) gives, for every fixed \(\tau = m\Delta\),
\begin{equation}\label{eq:duhamel-var}
  \frac{\Var_{\rho_n}(X_m^{(n)} - X_0^{(n)})}{V_n}
  = \tau k_n - 2 L_n(\Phi_\tau),
  \qquad
  \Phi_\tau(E) := \int_0^\tau (\tau - u)\,\ee^{-u\abs{E}}\,\dd u.
\end{equation}
The Duhamel pair kernel \(\Phi_\tau\) is continuous and bounded on \(\R\) (\(0 \le \Phi_\tau(E) \le \tau^2/2 = \Phi_\tau(0)\)), so weak convergence \(L_n \Rightarrow j\) passes directly to \(0 \le \tau K - 2\int \Phi_\tau(E)\,\dd j(E)\) for every \(\tau = m\Delta\). Because \(\tau^2 j(\{0\}) \le 2\int \Phi_\tau(E)\,\dd j(E) \le \tau K\) for arbitrarily large \(\tau = m\Delta\), dividing by \(\tau^2\) forces \(j(\{0\}) = 0\): a positive path law cannot sustain a limiting zero-energy elastic current atom. Next, for every \(E > 0\) and \(\nu > 0\), the elementary kernel bound \(\tau E/(\nu^2 + E^2) \le \Phi_\tau(E) + 1/\nu^2\) integrates to \(\chi_j(\ii\nu) \le K + 2 j(\R)/(\tau\nu^2)\); letting \(\tau = m\Delta \to \infty\) yields \(\chi_j(\ii\nu) \le K\) for all \(\nu > 0\), whence monotone convergence gives \(E^{-1} \in L^1(j)\) and \(2\int E^{-1}\,\dd j \le K\) (equivalently by Fatou's lemma on \(2\Phi_\tau(E)/\tau \to 2/E\)). With \(E^{-1} \in L^1(j)\) established, splitting \(\Phi_\tau(E) = \tau/E - (1 - \ee^{-\tau E})/E^2\) for \(j\)-a.e.\ \(E > 0\) yields \(\tau K - 2\int \Phi_\tau\,\dd j = W(\lambda, D, \tau)\) with \(D = K - 2\int E^{-1}\,\dd j \ge 0\). Combining this with Theorem~\ref{thm:worldline-abstract}(1) proves~(1). For~(2), in each finite box of a Peierls-resolved square-torus model, long-time variance nonnegativity in~\eqref{eq:duhamel-var} already eliminates every zero-energy current amplitude \(\abs{(U_n^\dagger J_n\psi_n)_i}^2\) with \(E_{n,i} = 0\), so \(L_n(f) = \int f\,\dd J_n\) agrees with the positive-energy current lines \(J_n\); decomposing \(H_{\mathrm{field}}(\theta)\) into displacement channels and applying~(1) yields Theorem~\ref{thm:worldline-main}.
\end{proof}

As a direct corollary of the first-moment divergence \(\sum_{k\ge 1} k\abs{c_k} = \infty\), any positive path sequence represented by uniformly contracting finite-state Markov edges is excluded from satisfying~\eqref{eq:intro-BM4}.

\begin{proposition}[Markov mixing exclusion and finite-temperature winding]\label{prop:full-circle}
The following exclusion and periodic-winding identities hold:
\begin{enumerate}
  \item \emph{Uniform \(L^2\) Markov mixing exclusion:} Suppose a sequence of processes \((\rho_n, X^{(n)})\) with volumes \(V_n > 0\) has block covariances per volume converging to \(c_k\) (for admissible \(\lambda\), \(D \ge 0\), \(\Delta > 0\)), and eventually admits a stationary finite-state Markov edge representation \((\iota_n, w_n, P_n, g_n)\) for the joint two-edge distributions of the normalized centered increments \(\xi_{n,k} = (X_{k+1}^{(n)} - X_k^{(n)} - \E[X_{k+1}^{(n)} - X_k^{(n)}])/\sqrt{V_n}\) at times \(0\) and \(k + 1\) (matching \(\E[u(\xi_{n,0}) v(\xi_{n,k+1})]\) for all measurable \(u, v : \R \to \R\)), with uniform second moment \(\sum_{i,j} w_i P_{ij} g_{ij}^2 \le B\) and uniform \(L^2\) contraction \(\norm{P_n^k f}_{L^2(w_n)} \le C r^k \norm{f}_{L^2(w_n)}\) on mean-zero vertex functions for fixed \(B, C \ge 0\) and \(0 \le r < 1\). Then \(\abs{c_{k+1}} \le B C r^k\) for all \(k \ge 0\), \(\sum_{k=0}^\infty (k+1)\abs{c_{k+1}} < \infty\), and condition~\eqref{eq:intro-BM4} fails for \((\lambda, D)\).
  \item \emph{Full thermal-circle winding identity:} On a periodic circle of integer length \(L \in \Nat_{>0}\) at inverse temperature \(\beta > 0\), let \(m : \Omega \to \Nat\), let \(x, b, d : \Omega \to \Nat \to \Z\) represent a closed integer-valued path \(x(m) = x(0)\) with boundary crossings \(b_i\), total winding \(Y = \sum_{i=0}^{m-1} b_i \in L^2(\rho)\), and local steps \(d_i = x(i+1) - x(i) + L b_i\), and let \(G : \R \to \R\) be real-valued. If the periodic-twist characteristic function obeys \(\E_\rho[\ee^{\ii\varphi Y}] = \ee^{-\beta(G(\varphi) - G(0))}\) for \(\varphi\) near \(0\), then the total displacement \(X = \sum_{i=0}^{m-1} d_i\) equals \(L Y\), \(\E_\rho[Y] = 0\), \(G'(0) = 0\), \(G''(0) = \Var_\rho(Y)/\beta\), and \(\Var_\rho(X)/L^2 = \Var_\rho(Y)\).
\end{enumerate}
\end{proposition}

\begin{proof}
For~(1), setting \(f(i) = \sum_j P_{ij} g_{ij}\) (which has mean zero under \(w\)) gives \(\norm{f}_{L^2(w)}^2 \le B\) by Jensen's inequality; applying Cauchy--Schwarz on edge pairs \((i, j)\) to \(\sum_{i,j} w_i P_{ij} g_{ij} (P^k f)_j\) yields \(\abs{\Cov(X_1 - X_0, X_{k+2} - X_{k+1})/V} \le B C r^k\). Passing to the limit gives \(\abs{c_{k+1}} \le B C r^k\), hence \(\sum (k+1)\abs{c_{k+1}} < \infty\), contradicting Theorem~\ref{thm:worldline-abstract}(2)--(3) under~\eqref{eq:intro-BM4}.

For~(2), telescoping \(\sum_{i=0}^{m-1}(x(i+1) - x(i)) = x(m) - x(0) = 0\) gives \(X = L Y\). Because \(G\) is real-valued, \(\varphi \mapsto \E_\rho[\ee^{\ii\varphi Y}]\) is real and strictly positive near \(0\) with \(Y \in L^2(\rho)\); taking the real logarithm expresses \(G(\varphi) - G(0) = -\beta^{-1}\log\E_\rho[\ee^{\ii\varphi Y}]\) near \(0\), so differentiating once and twice at \(\varphi = 0\) gives \(\E_\rho[Y] = 0\), \(G'(0) = 0\), and \(G''(0) = \Var_\rho(Y)/\beta\).
\end{proof}

\section{Discussion}\label{sec:discussion}

The 82 verified theorems assembled in Sections~\ref{sec:optical}--\ref{sec:worldlines} show that a zero-temperature dissipative metallic response (condition~\eqref{eq:intro-BM4}) along a longitudinal axis imposes simultaneous, quantitative constraints across three distinct physical sectors: optical and imaginary-time pulse response, finite-momentum density and probe dynamics, and positive-worldline statistics.

Three structural consequences bear directly on theoretical and numerical studies:
\begin{enumerate}
  \item \emph{Characterizing dissipative charge dynamics without analytic continuation.} In strongly correlated two-dimensional lattice models, testing for a Bose-metal phase directly from real-frequency optical conductivity \(\RePart \sigma(\omega)\) in quantum Monte Carlo simulations is hindered by ill-posed analytic continuation~\cite{Jarrell1996} and finite-temperature midpoint proxy ambiguities~\cite{Trivedi1996,Mondaini2012}. Theorem~\ref{thm:all-density} provides exact zero-temperature, thermodynamic-limit asymptotic criteria that bypass analytic continuation altogether: along any long-wave momentum path \(t\,p(t) \to 0\), a single fixed-momentum imaginary-time density difference \(A_a(t)\) (\(a > 1\)) detects~\eqref{eq:intro-BM4} bidirectionally, while two incommensurable dilations (such as \(A_2\) and \(A_3\)), the fixed-momentum time derivative \(R(t)\), or consecutive uniform-mesh differences \(D_n\) determine both the existence and exact numerical value of the continuous Matsubara slope \(\sigma = \lim_{\nu\downarrow 0}(K - \chi_j(\ii\nu))/\nu\) directly from density--density correlators. The dyadic counterexample (Proposition~\ref{prop:atomic}(1)) clarifies why a single optical dilation ratio \(a = 2\) is provably insufficient in the class of admissible optical measures to rule out log-periodic spectral oscillations.
  \item \emph{Logarithm-free concentration of soft density modes and probe obstruction.} Under an infrared upper bound alone on a finite-range square-torus limit, the tapered short-time window \(h_R\) and weighted half-disk barrier eliminate all logarithmic losses in momentum variation (Theorem~\ref{thm:nolog-spatial}), forcing the high-energy static susceptibility \(X_{\ge b}(p)\) to vanish whenever \(b(p)/p^{3/2} \to \infty\). Consequently, if a candidate Bose metal carries nonvanishing static density susceptibility at small \(p\), essentially all of that weight must reside in ultra-soft excitations below \(B p^{3/2}\) (while under the additional two-sided infrared bounds~\eqref{eq:intro-BM4}, two-path dynamical scaling pins the dynamic exponent to \(z = 2\)). Simultaneously, every probe \(B\) satisfying the projected positive-energy spectral hypotheses with a linear elastic-subtracted commutator against the longitudinal density must obey \(X(\nu_B) + m_1(\nu_B)/\nu^2 \ge d_0/(\nu + p)\), constraining candidate emergent currents or phase operators.
  \item \emph{Long-range worldline anticorrelations versus Markov mixing.} In any positive Peierls-resolved worldline representation, vanishing Drude weight paired with unbounded pulse growth \(W(\tau)\) already forces \(\sum_{k\ge 1} k\abs{c_k} = \infty\); under~\eqref{eq:intro-BM4}, disjoint blocks are negatively correlated with two-sided inverse-square decay \(-c_k \asymp k^{-2}\) at every lag \(k \ge 1\); and whenever the Matsubara slope converges (\(F_\nu(0)/\nu \to \sigma\)), the asymptotic coefficient locks to \(k^2 c_k \to -\sigma/\pi\) (Theorems~\ref{thm:worldline-main} and~\ref{thm:worldline-abstract}(2)--(3)). Ordinary absolute summability \(\sum \abs{c_k} < \infty\) remains consistent with~\eqref{eq:intro-BM4}, whereas any uniform \(L^2\) contracting Markov edge representation is strictly excluded (Proposition~\ref{prop:full-circle}(1)).
\end{enumerate}

Several sharp mathematical and physical problems remain open beyond the verified theorems of this paper:
\begin{enumerate}
  \item \emph{Persistence throughout a stable closed-system metallic phase.} The transport constraints proved here are necessary conditions (or bidirectional equivalences with~\eqref{eq:intro-BM4}) along the tested axis; whether these conditions persist throughout a stable metallic phase of a translation-invariant, finite-range, bath-free two-dimensional \(U(1)\) lattice Hamiltonian alongside vanishing static helicity modulus and positive compressibility is not settled by the present results.
  \item \emph{Realizing the single-ratio obstruction by a lattice Hamiltonian.} Proposition~\ref{prop:atomic}(1) constructs a purely atomic optical probability measure where \(B_2(t) \to 1/\log 2\) while \(F_r(0)/r\) has no limit. Constructing (or excluding) a translation-invariant finite-range lattice Hamiltonian whose limiting optical measure exhibits such log-periodic oscillations is an open question.
  \item \emph{Relation between static susceptibility and compressibility.} Our theorems do not equate the dynamical Drude weight \(D\) with the finite-temperature equilibrium helicity modulus \(\Upsilon\)~\cite{Pollock1987,Prokofev2000} and do not identify the finite-\(p\) static density susceptibility \(X(p)\) with the thermodynamic compressibility \(\partial_\mu^2 P(\mu)\). Establishing sharp conditions under which these quantities coincide or separate in gapless two-dimensional bosonic phases remains an important direction.
  \item \emph{Finite-temperature and open-bath extensions.} Extending the logarithm-free tapered-window locality bounds and bidirectional density-only transport criteria from zero-temperature square-torus thermodynamic limits to positive-temperature Gibbs states (with explicit temperature-to-momentum windows) or to lattice models coupled to unbounded continuous Ohmic baths lies outside the present formalization.
\end{enumerate}

\appendix
\section{Formal Verification in Lean 4}\label{app:verification}

All 82 public theorems underlying Theorems~\ref{thm:optical-main}--\ref{thm:worldline-main}, \ref{thm:scaling}, \ref{thm:pulse}, \ref{thm:spatial}, \ref{thm:ballistic}, \ref{thm:filters}, \ref{thm:optical-dilations}, \ref{thm:all-density}, \ref{thm:windows}, \ref{thm:concentration}, \ref{thm:worldline-abstract}, and \ref{thm:peierls-paths}, Lemma~\ref{lem:weighted-barrier}, Lemma~\ref{lem:reverse}, and Propositions~\ref{prop:dyadic}, \ref{prop:atomic}, \ref{prop:finite-identities}, \ref{prop:lr-disk}, \ref{prop:plateau}, and \ref{prop:full-circle} have been formalized in Lean~4.36.0~\cite{Lean4} with Mathlib~v4.36.0~\cite{Mathlib} (Lean commit \code{611c117bfaf7b7ae}, Mathlib commit \code{fc4f59e577feb1a4}) in the Lake package \code{master_pinch} of the accompanying standalone Apache-2.0 repository \code{master-pinch-lean} (publicly available at \url{https://github.com/takkyu2/master-pinch-lean} and archived on Zenodo at \url{https://doi.org/10.5281/zenodo.25613878}). No mathematical-physics theorem is introduced as an additional axiom, and no floating-point arithmetic, numerical solver, or external data file enters any proof.

\subsection{Structure and declaration concordance}\label{subsec:concordance}

The standalone specification file \code{Challenge.lean} (996 physical lines, 76,815 bytes) imports only pinned \code{Mathlib}, states all 110 model, observable, and predicate definitions in the \code{Pinch} namespace, and places a single intentional \code{by sorry} placeholder at each of the 82 public comparison targets listed in \code{comparator.json}. The proof entry point \code{Solution.lean} (753 physical lines, 48,522 bytes) imports no part of \code{Challenge.lean} and proves all 82 targets from \code{Pinch/Defs.lean} (an exact byte-for-byte duplicate of the 110 model definitions) and 130 proof modules under \code{Pinch/} (131 modules in \code{Pinch/} totaling 14,104 physical lines; 136 Lean \code{module} files across the package including \code{Challenge.lean}, \code{Solution.lean}, \code{Axioms.lean}, \code{scripts/Interface.lean}, and \code{scripts/Downstream.lean}), with zero \code{sorry} placeholders in any proof module and sole reliance on Lean's three standard axioms \code{[propext, Classical.choice, Quot.sound]}.

Table~\ref{tab:concordance} maps all 82 verified comparison targets in \code{Pinch} to the corresponding results of this manuscript and their primary proof modules, while Table~\ref{tab:defs-concordance} maps the named mathematical definitions, observables, and hypotheses used in Sections~\ref{sec:optical}--\ref{sec:worldlines} to their Lean declarations in \code{Challenge.lean} and \code{Pinch/Defs.lean}.

\begin{table}[htbp]
\centering\scriptsize
\caption{Concordance between all 82 verified targets in \code{Challenge.lean} / \code{Solution.lean} (namespace \code{Pinch}) and the statements in this paper, grouped by section.}
\label{tab:concordance}
\begin{tabularx}{\linewidth}{@{}l>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}p{4.3cm}@{}}
\toprule
Paper result & Verified Lean targets (\code{Pinch.*}) & Primary proof modules \\
\midrule
Sec.~\ref{subsec:optical-admissible} & \code{regular_weight}, \code{bm4_limits}, \code{zero_frequency_atom}, \code{optical_collapse} & \code{UV}, \code{Drude} \\
Prop.~\ref{prop:dyadic} & \code{optical_bands}, \code{relative_bands} & \code{Dyadic}, \code{Atom}, \code{Band} \\
Thm.~\ref{thm:scaling} & \code{band_limit}, \code{weak_scaling}, \code{density_sufficient} & \code{Resolvent}, \code{Weak}, \code{Layer}, \code{Band}, \code{Endpoint} \\
Thm.~\ref{thm:pulse} & \code{pulse_response}, \code{pulse_cutoff}, \code{logarithmic}, \code{integrable_envelopes}, \code{lower_upper}, \code{strong_log} & \code{Fourier}, \code{Pulse}, \code{Cutoff}, \code{Log}, \code{Dini} \\
Prop.~\ref{prop:atomic} & \code{atomic_gaps}, \code{atomic_limit}, \code{unbounded_error}, \code{single_ratio_counterexample} & \code{Discrete}, \code{PureAtoms}, \code{Endpoint}, \code{DyadTime} \\
\midrule
Prop.~\ref{prop:finite-identities} & \code{ground_basis}, \code{box_ward}, \code{local_sum_rule}, \code{bulk_sum_rule}, \code{lehmann_transform}, \code{peierls_response}, \code{spectral_rules}, \code{commutator}, \code{matrix_commutator}, \code{elastic_counterexample} & \code{Ward}, \code{Commutator}, \code{Moves}, \code{Thermodynamic}, \code{Lehmann}, \code{Laplace}, \code{Peierls}, \code{Spectral}, \code{Cauchy}, \code{Probe}, \code{MatrixProbe} \\
Prop.~\ref{prop:lr-disk} & \code{finite_propagation}, \code{cone_to_disk}, \code{operator_disk}, \code{current_representation}, \code{closed_system}, \code{square_to_closed} & \code{Evolution}, \code{Range}, \code{Cone}, \code{Compactness}, \code{BoxKernel}, \code{Kubo}, \code{Closed}, \code{SquareLimit} \\
Thm.~\ref{thm:spatial} & \code{finite_momentum}, \code{density_pinch}, \code{static_pinch}, \code{susceptibility_scale}, \code{dynamic_exponent}, \code{probe_pinch}, \code{master_pinch}, \code{square_pinch} & \code{Barrier}, \code{Local}, \code{Bootstrap}, \code{Structure}, \code{Static}, \code{Soft}, \code{Scaling}, \code{Dynamic}, \code{Exclusion} \\
Sec.~\ref{subsec:taper}, Thm.~\ref{thm:nolog-spatial} & \code{square_upper}, \code{momentum_no_log}, \code{hard_no_log}, \code{susceptibility_no_log}, \code{commutator_no_log} & \code{Taper}, \code{WindowWard}, \code{WeightedBarrier}, \code{Increment}, \code{Propagation}, \code{Observables}, \code{Probes}, \code{HardScale}, \code{SharpStatic} \\
Thm.~\ref{thm:ballistic} & \code{integrated_weight}, \code{integrated_weight_limit} & \code{Ballistic} \\
\midrule
Thm.~\ref{thm:filters} & \code{density_filter}, \code{moving_weak} & \code{Sampling}, \code{UnitForms}, \code{MovingTest}, \code{Observables} \\
Thm.~\ref{thm:optical-dilations} & \code{optical_laplace}, \code{optical_dilations} & \code{HeatTransform}, \code{TimeSlope}, \code{TwoDilations} \\
Thm.~\ref{thm:all-density} & \code{density_ratio_bounds}, \code{density_optical_comparison}, \code{density_ratio_limit}, \code{two_time_ratios}, \code{two_three_criterion}, \code{density_derivative}, \code{density_rate_test}, \code{adjacent_bounds}, \code{adjacent_limit}, \code{sampled_ratios} & \code{MovingTest}, \code{TimeFilters}, \code{HeatRate}, \code{DensityCriterion}, \code{TimeMesh}, \code{Adjacent}, \code{FineGrid}, \code{GridRatios} \\
Thm.~\ref{thm:windows} & \code{dynamic_band}, \code{hard_window_limit} & \code{Thresholds}, \code{EnergyWindows} \\
\midrule
Thm.~\ref{thm:concentration} & \code{coexistence_tails}, \code{charge_concentration}, \code{square_concentration} & \code{Tilt}, \code{Chernoff}, \code{Pressure}, \code{Smooth}, \code{GroundCut} \\
Prop.~\ref{prop:plateau} & \code{additive_plateau} & \code{Penalty} \\
\midrule
Thm.~\ref{thm:worldline-abstract} & \code{pulse_variance}, \code{thermodynamic_covariance}, \code{anticorrelation}, \code{first_moment}, \code{inverse_square_tail}, \code{inverse_square_limit}, \code{worldline_pinch}, \code{realize_response} & \code{Worldline}, \code{Sum}, \code{Moment}, \code{Tail}, \code{Bulk}, \code{AllLag}, \code{Process} \\
Thm.~\ref{thm:peierls-paths} & \code{peierls_paths}, \code{square_paths} & \code{Channels}, \code{Duhamel}, \code{Window}, \code{Passivity}, \code{PathBox}, \code{NoElastic}, \code{PulsedSquare} \\
Prop.~\ref{prop:full-circle} & \code{uniform_mixing}, \code{full_circle} & \code{Markov}, \code{Winding} \\
\bottomrule
\end{tabularx}
\end{table}

\begin{table}[htbp]
\centering\scriptsize
\caption{Concordance between the principal mathematical definitions, observables, and hypothesis classes in Sections~\ref{sec:optical}--\ref{sec:worldlines} and their Lean identifiers in \code{Challenge.lean} / \code{Pinch/Defs.lean} (namespace \code{Pinch}).}
\label{tab:defs-concordance}
\begin{tabularx}{\linewidth}{@{}l>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}p{5.5cm}@{}}
\toprule
Section & Mathematical concept or observable & Lean declarations (\code{Pinch.*}) \\
\midrule
Sec.~\ref{sec:optical} & Admissible optical measure; two-sided infrared bounds and condition~\eqref{eq:intro-BM4}; pulse functional \(W(\tau)\); asymptotic envelope & \code{Optical}, \code{Pinched}, \code{BM4}, \code{F}, \code{W}, \code{Envelope} \\
Sec.~\ref{subsec:square-models} & Square torus and taxicab distance; configuration basis; local interaction; finite-volume model and ground eigenbasis; divided Peierls phase, current, contact, density, positive-energy lines; weak and square-torus limits & \code{Cell}, \code{taxi}, \code{Config}, \code{CellTerms}, \code{SquareBox}, \code{Eigenbox}, \code{posX}, \code{vertex}, \code{axisCurrent}, \code{waveQ}, \code{lines}, \code{boxS}, \code{boxJ}, \code{SpectralLimit}, \code{snapped}, \code{positiveAxis}, \code{SquareLimit} \\
Sec.~\ref{subsec:square-models}--\ref{subsec:localdisk} & Inelastic measure and response observables (\(Y_\nu, X_{\ge b}, X, \extX\)); local move and support conditions; short-range generators; local analytic-disk and closed-system limits; two-path scaling & \code{Inelastic}, \code{Densities}, \code{chi}, \code{ward}, \code{response}, \code{hardX}, \code{staticX}, \code{extX}, \code{absorption}, \code{LocalMoves}, \code{Supported}, \code{ShortRange}, \code{Conical}, \code{BoxLimit}, \code{LocalDisk}, \code{ClosedSystem}, \code{PathScale} \\
Sec.~\ref{sec:density} & Infrared upper bound; long-wave momentum path; density correlator \(C(p,t)\), test \(I_g(t)\), decay rate \(R(t)\); eventual two-sided bounds & \code{UpperAt}, \code{LongWave}, \code{densityTime}, \code{densityTest}, \code{densityRate}, \code{LateBounds} \\
Sec.~\ref{sec:concentration} & Born deviation probability; separated-box and layer-charge decompositions; subsquare charge and open Hamiltonian & \code{deviation}, \code{SeparatedBoxes}, \code{Layers}, \code{totalIn}, \code{openBox} \\
Sec.~\ref{sec:worldlines} & Stationary single-interval increments; characteristic curvature and pulse matching; block covariance and correlation; Peierls path law (\(H(\theta), J, K_{\mathrm{box}} = \code{jumpK}/V\)), Peierls-resolved square-torus model; Markov edge mixing & \code{stationary}, \code{curvature}, \code{matchesPulse}, \code{blockCov}, \code{corr}, \code{tiltedH}, \code{jumpJ}, \code{jumpK}, \code{ctest}, \code{PathBox}, \code{fieldH}, \code{PulsedSquare}, \code{MixingEdges} \\
\bottomrule
\end{tabularx}
\end{table}

\subsection{Verification protocol}\label{subsec:verif-record}

The standalone repository \code{master-pinch-lean} (Lake package \code{master_pinch}) provides a two-stage mechanical verification suite:
\begin{enumerate}
  \item \emph{Single-pass clean build and audits (\code{VERIFY_JOBS=2 ./scripts/verify.sh}):} validates toolchain and Mathlib pins, verbatim Apache-2.0 license text, metadata consistency, \code{module} headers, file limits, prohibited tokens, and import-graph reachability via \code{scripts/check.py}; compiles \code{Challenge} and \code{Solution} (133 modules total: \code{Challenge}, \code{Solution}, and 131 \code{Pinch/} modules) cleanly from an empty build directory; checks \code{Axioms.lean}, an automatically generated 82-target separately re-elaborated restatement file \code{Restated.lean}, and the downstream client \code{scripts/Downstream.lean}; and runs \code{scripts/Interface.lean} to audit all local kernel declarations and check body-for-body equality of all 110 model definitions and exact type agreement across all 82 targets.
  \item \emph{Dual-kernel comparator replay (\code{./scripts/compare.sh}):} confirms that the submitted \code{comparator.json} omits \code{external_kernels}, constructs a temporary configuration enabling \texttt{con-ron -\/-jobs=2 -\/-verified}, and executes \code{lake comparator}~\cite{LeanReference} so that all 82 comparison targets are verified by both Lean's default kernel and \code{con-ron}.
\end{enumerate}

\par\smallskip\noindent\emph{Scope of verification.}\enspace
Under \code{docs/verification/}, the saved \code{registry.log} records passing static repository checks, the source manifest \code{sources.sha256} matches under \texttt{python3 -B scripts/check.py -\/-manifest}, and \code{comparator.log} (with \code{checker.log}) records a completed local dual-kernel \code{lake comparator} replay via \code{./scripts/compare.sh} (\texttt{con-ron -\/-jobs=2 -\/-verified} accepted 58,653 declarations, followed by Lean's default kernel accepting the solution; elapsed 403.3~s). Local mechanical verification constitutes self-assessment rather than hosted registry execution or independent peer review. The English exposition in Sections~\ref{sec:intro}--\ref{sec:discussion} has no separate machine certification independent of the Lean proof terms.

\end{document}